\documentclass[11pt,a4paper,leqno]{amsart}

\usepackage[latin1]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsfonts}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{palatino}
\usepackage{xcolor}
\usepackage{esint}
\usepackage[
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
]{hyperref}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\numberwithin{equation}{section}

\swapnumbers
\theoremstyle{plain}
\newtheorem{thm}[equation]{Theorem}
\newtheorem{lem}[equation]{Lemma}
\newtheorem{prop}[equation]{Proposition}
\newtheorem{cor}[equation]{Corollary}

\theoremstyle{remark}
\newtheorem{exmp}[equation]{Example}

\usepackage{microtype}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cK}{\mathcal K}
\newcommand{\vf}{\vec f}
\newcommand{\vr}{\vec r}
\newcommand{\vw}{\vec w}
\newcommand{\rd}{\R^d}
\newcommand{\sd}{\mathbb S^{d-1}}
\newcommand{\sdd}{\mathbb S^{2d-1}}
\newcommand{\einf}{\mathop{\rm ess\,inf}}
\newcommand{\pairing}[2]{\langle #1,#2\rangle}
\newcommand{\av}[2]{\langle #1\rangle_{#2}}
\newcommand{\nav}[3]{\langle #1\rangle_{#2,#3}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tcut}{T_{\Omega,\eps,A}}
\newcommand{\To}{T_\Omega}
\newcommand{\RHS}{\mathrm{RH}}
\newcommand{\samp}[1]{\|#1\|_{\mathsf S}}
\newcommand{\sphint}{\int_{\sd}}
\newcommand{\wh}{\widehat}
\hypersetup{pdftitle={Endpoint sparse bounds for rough bilinear singular integrals},
 pdfauthor={Yuhao Wu},bookmarksnumbered=true}

\title{Endpoint sparse bounds for rough bilinear singular integrals}
\author{Yuhao Wu}
\address{Center for Applied Mathematics, Tianjin University, Weijin Road 92, 300072 Tianjin, China}
\email{yuhao\_wu@tju.edu.cn}
\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother
\begin{document}
\allowdisplaybreaks[2]
\begin{abstract}
We prove that bilinear homogeneous singular integrals with bounded
mean-zero angular part admit sparse bounds with exponents $(1,p,p)$
in any order for every $1<p<\infty$.
The linear dependence on $p'$ is sharp as $p\rightarrow1$.
As a consequence, we recover weak endpoint estimate
for $L^1\times L^q$ inputs, $1<q\le\infty$.
We also establish Sawyer-type inequalities under both separate
and joint weight conditions.
\end{abstract}
\maketitle

\section{Introduction and main results}

A classical theorem of Calder\'on and Zygmund \cite{CZ} asserts that
the singular integral with kernel $|x|^{-d}\omega(x/|x|)$ is bounded
on $L^p(\rd)$ for $1<p<\infty$ whenever $\omega\in L\log L(\sd)$
has mean zero. Seeger \cite{Seeger} proved the weak type $(1,1)$
estimate under the same assumption on $\omega$. Thus the passage
to the weak endpoint requires no additional regularity of the kernel.

In this paper we are concerned with the corresponding question for
bilinear singular integrals. Let $d\ge1$ and let
$\Omega\in L^\infty(\sdd)$ have mean zero with respect to surface
measure $\varsigma$. We consider
\[
 T_\Omega(f,g)(x)=\operatorname{p.v.}\int_{\R^{2d}}
  K(u,v)f(x-u)g(x-v)\dd u\dd v,\qquad
 K(w)=\frac{\Omega(w/|w|)}{|w|^{2d}},
\]
where $w=(u,v)\ne0$. We denote by $\Tcut$ the integral restricted to
$\eps<|w|<A$. We use the pairing $\pairing{F}{h}=\int_{\rd}Fh$ and initially
take $f,g,h\in L^\infty_c(\rd)$.

The study of $\To$ goes back to Coifman and Meyer \cite{CM}, who
considered angular functions of bounded variation on the circle.
For Lipschitz continuous $\Omega$, the multilinear
Calder\'on--Zygmund theory of Grafakos and Torres \cite{GT} gives
\[
 \To\colon L^a\times L^b\longrightarrow L^c,\qquad
 1<a,b<\infty,\qquad \frac1c=\frac1a+\frac1b,
\]
as well as the endpoint estimate
$\To\colon L^1\times L^1\to L^{1/2,\infty}$.
Grafakos, He and Honz\'ik \cite{GHH} showed that the entire range
of strong type estimates above remains valid for bounded $\Omega$.

For $\Omega\in L^s(\sdd)$, $1<s<\infty$, He and Park \cite{HP}
obtained the same strong type estimate under the conditions
$s>4/3$ and $1/a+1/b+1/s<2$. The multilinear results of Grafakos,
He, Honz\'ik and Park \cite{GHHP} and Dosidis and Slav\'ikov\'a
\cite{DS} show that the latter inequality alone describes the
optimal open range for $1<a,b<\infty$. Park \cite{Park} obtained
the corresponding estimates for the maximal truncation.

When $c\ge1$, the condition $1/c+1/s<2$ allows $s$ to be arbitrarily
close to one. In this range Cen \cite{Cen} proved that the assumption
$\Omega\in L\log L$ suffices for both the principal value and the
maximal truncation. Zeng \cite{Zeng} obtained variational estimates
for the bilinear operator under the same assumption.

Thus one can take $L^1$ as the target space even for certain
unbounded angular functions. What happens when $L^1$ is an input
space? For two $L^1$ inputs the answer is quite different.
Honz\'ik \cite[Theorem~1.1]{Honzik} constructed, in every dimension, a
bounded mean-zero $\Omega$ for which $\To$ fails to map
$L^1\times L^1$ into $L^{1/2,\infty}$. More generally, his
multilinear counterexample applies whenever at least two input
exponents are equal to one.

This observation led Honz\'ik \cite[Section~5]{Honzik} to ask
whether the weak type estimate holds when exactly one input
exponent is equal to one. In the bilinear case the question is
whether, for every bounded mean-zero $\Omega$,
\[
 \To\colon L^1\times L^q\longrightarrow L^{r,\infty},
 \qquad 1<q\le\infty,\qquad \frac1r=1+\frac1q.
\]
Cen answered this question in the affirmative for multilinear
singular integrals and their maximal truncations, first on the real
line \cite[Theorem~1.8]{Cen} and then in higher dimensions
\cite[Theorem~1.1]{CenWeak}. In the bilinear case with $d\ge2$,
the latter result allows $\Omega\in L^{q'}$ for $1<q<\infty$
and $\Omega\in L\log L$ for $q=\infty$.

For bounded $\Omega$, we obtained the above weak-type estimate
for $\To$ in higher dimensions independently of Cen
\cite{CenWeak}. Our proof is based on sparse domination of the
associated trilinear forms and also yields the estimate for
$\Tcut$ uniformly in $\eps$ and $A$.

For a cube $Q$ with sides parallel to the coordinate axes, write
\[
 \av{f}{Q}=\frac1{|Q|}\int_Q f,\qquad
 \nav{f}{s}{Q}=\av{|f|^s}{Q}^{1/s}\quad(1\le s<\infty).
\]
A family $\cS$ of cubes is $\eta$-sparse if there exist pairwise
disjoint measurable sets $E_Q\subset Q$ with $|E_Q|\ge\eta|Q|$.
Fix $\eta=(2\cdot3^d)^{-1}$. For $\vr=(r_1,r_2,r_3)$ and
$\vf=(f_1,f_2,f_3)$, let
\[
 \cA_{\vr}(\vf)=\sup_{\cS}
 \sum_{Q\in\cS}|Q|\prod_{i=1}^3\nav{f_i}{r_i}{Q},
\]
where the supremum runs over all such families.

For linear rough singular integrals with bounded angular part,
Conde-Alonso, Culiuc, Di Plinio and Ou \cite[Theorem~A]{CDPO}
proved a sparse bound with exponents $(1,p)$ for every $p>1$,
with constant of order at most $p'$. In the bilinear setting,
Barron \cite[Theorem~1]{Barron} obtained
\[
 |\pairing{\To(f_1,f_2)}{f_3}|
 \le C_{d,p}\|\Omega\|_\infty\,\cA_{(p,p,p)}(\vf),
 \qquad 1<p<\infty .
\]
Grafakos, Wang and Xue \cite{GWX} extended this result to
$\Omega\in L^s$ for $s>4/3$, with a restriction on $p$ depending on
$s$ and $d$. Dan and Xue \cite{DX} obtained multilinear sparse
bounds for $s>1$. More recently,
Cao, Du and Yabuta \cite[Theorem~1.2]{CDY} determined the optimal
open range of sparse exponents for multilinear rough singular
integrals. For bounded $\Omega$ in the bilinear case, this range consists of all
triples $1<r_i<\infty$ with $\sum_i1/r_i>1$.

We consider the part of the boundary where one of the exponents
equals one. To see the difficulty, let $E\subset Q$
have positive measure. Then
\[
 \frac{\nav{\one_E}{p}{Q}}{\nav{\one_E}{1}{Q}}
 =\left(\frac{|Q|}{|E|}\right)^{1/p'}.
\]
Hence, however close $p$ is to one, the $L^p$ average of the first
input may be arbitrarily large compared with its $L^1$ average.
On the other hand, a sparse bound with two $L^1$ input averages
would imply the weak type estimate disproved in \cite{Honzik}.
Can one replace just one of the three $L^p$ averages in Barron's
estimate by an $L^1$ average? If so, what is the order of the best
constant as $p\rightarrow1$?

Our first result shows that the $L^1$ average can be taken in any
of the three positions and that the best constant is of order $p'$.
\begin{thm}\label{thm:sparse}
Let $1<p<\infty$ and let $\vr$ be any permutation of $(1,p,p)$. Then
\begin{equation}\label{eq:sparse}
 \sup_{0<\eps<A<\infty}
 |\pairing{\Tcut(f_1,f_2)}{f_3}|
 \lesssim_d p'\|\Omega\|_\infty\,\cA_{\vr}(\vf),
 \qquad p'=\frac{p}{p-1}.
\end{equation}
The same estimate holds for $\To$. For each $d$ there is a single
$\Omega$ with $\|\Omega\|_\infty\le1$ for which the best constant for
$\To$ is at least $c_dp'$ for all $1<p\le2$, both for these permutations
and for $(p,p,p)$.
\end{thm}

The supremum in \eqref{eq:sparse} is taken outside the pairing.
Thus the estimate is uniform in the two truncation radii. It does
not give a sparse bound for the pointwise maximal truncation.

For $1\le r_i<\infty$ with $\sum_i1/r_i>1$, it follows by
monotonicity of the averages that the sparse bound holds whenever
at most one $r_i$ equals one. Conversely, no two of the averages
can be taken in $L^1$ uniformly over bounded mean-zero kernels,
even if one of them is the average of the testing function
(see Corollary~\ref{cor:range}).

Taking the $L^1$ average on the first input and choosing
$p=\min\{2,q\}$ gives \eqref{eq:weak}. For $d\ge2$, Cen
\cite[Proposition~2.4(iii)]{CenWeak} proved that the factor $q'$
is sharp even for a fixed kernel.
\begin{cor}\label{cor:weak}
Let $1<q\le\infty$, $1/r=1+1/q$, with $q'=1$ if $q=\infty$.
For $T=\To$ or $\Tcut$,
\begin{equation}\label{eq:weak}
 \|T(f,g)\|_{L^{r,\infty}}\lesssim_d
 q'\|\Omega\|_\infty\|f\|_1\|g\|_q .
\end{equation}
The inputs may be interchanged. For $d\ge2$ a fixed mean-zero
$\Omega$ of norm at most one satisfies
$\|\To\|_{L^1\times L^q\to L^{r,\infty}}\gtrsim_d q'$ for $1<q\le2$.
\end{cor}

We next consider a weighted version of \eqref{eq:weak}. Recall that
Sawyer \cite{Sawyer} proved that, for $u,v\in A_1(\R)$,
\[
 \left\|\frac{M(fv)}{v}\right\|_{L^{1,\infty}(uv)}
 \lesssim_{u,v}\|f\|_{L^1(uv)},
\]
where $M$ denotes the Hardy--Littlewood maximal operator.
Cruz-Uribe, Martell and P\'erez \cite{CMP} extended this inequality
to higher dimensions and to Calder\'on--Zygmund operators.
Li, Ombrosi and P\'erez \cite{LOP} showed that it suffices to assume
$u\in A_1$ and $v\in A_\infty$. Their result also applies to
linear rough singular integrals with bounded angular part, by the
Coifman--Fefferman inequality of Li, P\'erez, Rivera-R\'ios and
Roncal \cite{LPRR}. See also Caldarelli and Rivera-R\'ios
\cite{CRR} for quantitative estimates obtained by sparse domination.

In the multilinear setting, Lerner, Ombrosi, P\'erez, Torres and
Trujillo-Gonz\'alez \cite{LOPTT} introduced the classes $A_{\vec p}$
of multiple weights. Using these classes, Li, Ombrosi and Picardi
\cite{LOPic} obtained a multilinear analogue of Sawyer's inequality.
In the bilinear case, their result for Calder\'on--Zygmund operators
takes the form
\[
 \left\|\frac{T(f,g)}{v}\right\|_{L^{1/2,\infty}((w_1w_2v)^{1/2})}
 \lesssim \|f\|_{L^1(w_1)}\|g\|_{L^1(w_2)}.
\]
This holds if $w_1,w_2\in A_1$ and $v\in A_\infty$, or if
$(w_1,w_2)\in A_{(1,1)}$ and $(w_1w_2v)^{1/2}\in A_\infty$.

For $\To$ this estimate can fail even when all the weights are
identically one. In view of Corollary~\ref{cor:weak}, it is natural
to ask whether both sets of weight conditions have analogues when
the second input belongs to $L^q(w_2)$, $q>1$.

Let $1<q<\infty$ and $1/r=1+1/q$. The weight associated with the
pair $L^1(w_1)\times L^q(w_2)$ is $\nu=w_1^r w_2^{r/q}$. To see
how the denominator enters the estimate, observe that for every
$v>0$,
\[
 \left\|\frac{F}{v}\right\|_{L^r(\nu v^r)}
 =\|F\|_{L^r(\nu)}.
\]
In the weak type estimate the denominator changes the level
sets from $\{|F|>\alpha\}$ to $\{|F|>\alpha v\}$. For example,
$v=1$ and $v=\nu^{-1/r}$ give, respectively,
\[
 \|F\|_{L^{r,\infty}(\nu)}
 \qquad\text{and}\qquad
 \|\nu^{1/r}F\|_{L^{r,\infty}(\rd)}.
\]
These are the change of measure and multiplier formulations
studied by Nieraeth, Stockdale and Sweeting \cite{NSS}. Their
sparse hypotheses require $L^1$ averages of both inputs. For
the Sawyer inequality at $(1,q)$ we shall need an $L^1$ average
only on the first input.

We use the notation
\[
 \mu=\nu v^r,\qquad \sigma=w_2^{-1/(q-1)},\qquad
 \|H\|_{L^{r,\infty}(\mu)}
   =\sup_{\alpha>0}\alpha\,\mu(\{|H|>\alpha\})^{1/r}.
\]
Weights are positive and finite almost everywhere. A density also
denotes the measure it defines. Following \cite{LOPTT}, we write
$\vw=(w_1,w_2)\in A_{(1,q)}$ if
\begin{equation}\label{eq:joint}
 \mathfrak A=[\vw]_{A_{(1,q)}}:=
 \sup_Q\frac{\av{\nu}{Q}^{1/r}\av{\sigma}{Q}^{1/q'}}
                  {\einf_Q w_1}<\infty .
\end{equation}

Our second main result applies to any bilinear operator satisfying
the $(1,p,p)$ bound of Theorem~\ref{thm:sparse}.
\begin{thm}\label{thm:sawyer}
Suppose that $T$ is bilinear on $L^\infty_c(\rd)\times L^\infty_c(\rd)$,
has locally integrable outputs and satisfies, for some $K_*>0$,
\begin{equation}\label{eq:S}
 |\pairing{T(f,g)}{h}|
 \le K_*a'\cA_{(1,a,a)}(f,g,h),\qquad 1<a\le2 .
\end{equation}
If $1<q<\infty$, then
\begin{equation}\label{eq:mixed}
 \left\|\frac{T(f,g)}{v}\right\|_{L^{r,\infty}(\mu)}
 \le C K_* \|f\|_{L^1(w_1)}\|g\|_{L^q(w_2)}
\end{equation}
under either of the following assumptions.
\begin{itemize}
\item[\rm (I)] $w_1\in A_1$, $w_2\in A_q$ and $v\in A_\infty$.
\item[\rm (II)] $\vw\in A_{(1,q)}$ and $\mu\in A_\infty$.
\end{itemize}
The constant depends only on $d$, the sparseness parameter, $q$ and
the indicated weight characteristics. In {\rm(I)} no local integrability
of $\mu$ is required. If $w_1,w_2\in A_1$ and $v\in A_\infty$ are fixed,
one may take $C=C_{d,w_1,w_2,v}q'$ for all $1<q<\infty$.
At $q=\infty$, for $u\in A_1$ and $v\in A_\infty$,
\begin{equation}\label{eq:infty}
 \left\|\frac{T(fv,g)}{v}\right\|_{L^{1,\infty}(uv)}
 \lesssim_{d,u,v}K_* \|f\|_{L^1(uv)}\|g\|_\infty
\end{equation}
whenever $fv$ and $g$ are test functions.
\end{thm}

By Theorem~\ref{thm:sparse}, both $\To$ and $\Tcut$ satisfy
\eqref{eq:S} with $K_*=C_d\|\Omega\|_\infty$ in either input order.
For $d\ge2$, Corollary~\ref{cor:weak} shows that the factor $q'$ is
sharp already for $w_1=w_2=v=1$.

In particular, taking $v\equiv1$ in (II) yields the weighted
endpoint estimate
\[
 \|T_\Omega(f,g)\|_{L^{r,\infty}(\nu)}
 \lesssim
 \|\Omega\|_\infty
 \|f\|_{L^1(w_1)}\|g\|_{L^q(w_2)}
\]
for every $\vec w\in A_{(1,q)}$, since the latter condition
implies $\nu\in A_{2r}\subset A_\infty$.
The same estimate holds uniformly for $T_{\Omega,\eps,A}$.

The distinction between the two conditions on the denominator
is essential. In {\rm(I)} the $A_\infty$ condition is imposed on
$v$, whereas in {\rm(II)} it is imposed on the product $\nu v^r$.
Example~\ref{ex:joint} shows that under the joint condition
$\vw\in A_{(1,q)}$ the estimate can fail even for a bilinear Riesz
transform and $v\in A_1$ if the assumption on $\nu v^r$ is omitted.

\medskip
\noindent\textbf{Idea of the proof.}
The difficulty in obtaining an $L^1$ average is already apparent
for a function $b_L$ of mean zero supported on a cube $L$. At
distance $2^s\ell(L)$ from $L$, the size estimate for the kernel
costs $\|b_L\|_1$ at each scale. To sum in $s$, we need to gain
decay without using a higher norm of $b_L$.

To see how homogeneity enters the proof, let $t,u>0$ and
$\theta,\varphi\in\sd$. Then
\[
 K(t\theta,u\varphi)=t^{-2d}K\big(\theta,(u/t)\varphi\big).
\]
Following Cen \cite[Section~4]{Cen}, we expand in the logarithm of
the ratio $u/t$. Each Fourier mode $(u/t)^{i\tau}=t^{-i\tau}u^{i\tau}$
separates the two radial integrations. On the line each variable has
only two possible directions. In higher dimensions the coefficients
are functions on $\sd\times\sd$, and Parseval's identity gives only
square summability of their $L^2$ norms. We prove a sampling estimate
uniform in $\tau$ (Lemma~\ref{lem:sampling}) which allows us to use
this square summability while keeping only the $L^1$ norm of each
$b_L$.

In Section~\ref{sec:stop} we reduce the sparse bound to a decay
estimate for a family of disjoint cubes. Section~\ref{sec:gap}
deduces this estimate from the sampling lemma, which we prove
in Section~\ref{sec:sampling}. Section~\ref{sec:sharp} contains
the proof of Corollary~\ref{cor:weak}, the converse for the sparse
range and the sharpness examples. In Section~\ref{sec:separate}
we prove Theorem~\ref{thm:sawyer} under {\rm(I)} by estimating the
two inputs separately. Under {\rm(II)} this argument is no longer
available. In Section~\ref{sec:joint} we keep both averages on the
same cube and transfer them to the measure $\mu$.

% ----------------------------------------------------------------------
\section{Reduction to decay away from a bad cube}\label{sec:stop}
We first isolate the estimate that replaces kernel regularity in
the stopping argument. We normalize $\|\Omega\|_\infty=1$ in this and
the next section. For a dyadic cube $L$ let $c_L$ be its center,
$\ell(L)$ its side length and $s_L=\log_2\ell(L)$. We use $M_s f=M(|f|^s)^{1/s}$, where
$M$ is the uncentered Hardy--Littlewood maximal operator over cubes.

Suppose $b_L$ has integral zero on $L$ and $\|b_L\|_1\le |L|$.
If the remaining two functions are bounded by one, the size estimate
at distance $R\gg\ell(L)$ gives only
\[
 R^{-2d}\,\|b_L\|_1\,|B(0,R)|^2\lesssim_d |L| .
\]
For a smooth kernel one subtracts its value at $c_L$ and gains a
power of $\ell(L)/R$. In Barron's argument \cite[pp.~799--800]{Barron}
the estimate with decay involves an $L^2$ norm of the bad part.
Interpolating with a size bound at $L^1$ gives decay only at exponents
strictly above one. We shall keep the $L^1$ norm throughout and gain
a power of $\ell(L)/R$ after summing over $L$ with $R/\ell(L)$ fixed.

To see the geometry of the two remaining variables, take the position
of $b_L$ as the origin of the differences.
For $\vec x=(x_1,x_2,x_3)$ let
$\cK(\vec x)=K(x_3-x_1,x_3-x_2)$. Given a permutation $(i,k,l)$
of $(1,2,3)$ write
\[
 y=x_i,\qquad t=x_k-y,\qquad u=x_l-y,\qquad
 \cK(\vec x)=K_i(t,u).
\]
For example, in the orders $(3,1,2)$, $(1,2,3)$ and $(2,1,3)$ the
three kernels are $K(-t,-u)$, $K(u,u-t)$ and $K(u-t,u)$, respectively.
Each change of variables is invertible. In particular,
\[
 K_i(\alpha t,\alpha u)=\alpha^{-2d}K_i(t,u)\quad(\alpha>0),
 \qquad |K_i(t,u)|\lesssim\max(|t|,|u|)^{-2d}.
\]
We shall separate the two radial variables in Section~\ref{sec:gap}.
For this purpose it is convenient to cut off $|t|$ and $|u|$
individually. The passage from the original radial truncations to
these cutoffs will cost only two boundary terms.
Choose a nonincreasing smooth cutoff $\chi$ on $[0,\infty)$ equal to
one on $[0,1/4]$ and zero on $[1/2,\infty)$. Define
\[
 B_{i,j}(\vec x)=\chi(2^{-j}|t|)\chi(2^{-j}|u|),\qquad
 \cK_{i,j}=\cK(B_{i,j}-B_{i,j-1}).
\]
We put the distinguished argument first in
\[
 \Lambda_{i,j}(b,G,F)=
 \int_{\R^{3d}}\cK_{i,j}(\vec x)b(y)G(y+t)F(y+u)\dd y\dd t\dd u .
\]
On the support of $\cK_{i,j}$ all pairwise distances are at most
$2^j$, and $\max(|t|,|u|)\simeq2^j$. The following estimate supplies the
decay missing from the size bound.
\begin{prop}\label{prop:gap}
Let $\cL$ consist of disjoint dyadic cubes of total measure at most $V$.
Suppose
\[
 \supp b_L\subset L,\qquad \int b_L=0,\qquad \|b_L\|_1\le |L|.
\]
If $|G|,|F|\le1$ and each function is supported on a set of measure at
most $V$, then for every $s\in\N$, $s\ge1$,
\begin{equation}\label{eq:gap}
 \sum_{L\in\cL}|\Lambda_{i,s_L+s}(b_L,G,F)|
 \lesssim_d 2^{-s/192}V .
\end{equation}
\end{prop}

We defer the proof to Section~\ref{sec:gap}. The exact decay exponent
will play no role in the recursion. We first explain how any positive
exponent gives the factor $p'$.

\medskip
\noindent\textit{From bounded inputs to local averages.}
Keep the hypotheses of Proposition~\ref{prop:gap} on $\cL$, $b_L$
and the support sizes of $G,F$. In place of the pointwise bounds,
assume that $1<p\le2$ and
\begin{equation}\label{eq:local}
 \frac1{h^d}\int_{B(c_L,C_d h)}(|G|^p+|F|^p)\lesssim_d1,
 \qquad L\in\cL,\quad h\ge\ell(L),
\end{equation}
where $C_d$ is a sufficiently large dimensional constant. Then
\begin{equation}\label{eq:sum}
 \sum_{L\in\cL}\sum_{j>s_L}|\Lambda_{i,j}(b_L,G,F)|
 \lesssim_d p'V .
\end{equation}
Indeed, at a fixed gap $s=j-s_L$ a truncation at height $A_s$ costs
$A_s^2$ on the bounded part. We spend half the decay in \eqref{eq:gap}
on this factor. Thus $A_s^2=2^{s/384}$, and we put
$G_s=G\one_{\{|G|\le A_s\}}$ and $F_s=F\one_{\{|F|\le A_s\}}$.
Proposition~\ref{prop:gap} gives
\[
 \sum_L|\Lambda_{i,s_L+s}(b_L,G_s,F_s)|
 \lesssim 2^{-s/192}A_s^2 V=2^{-s/384}V .
\]
For $R=2^{s_L+s}$, $D=B(c_L,C_dR)$, \eqref{eq:local} gives
\[
 R^{-d}\int_D |G-G_s|
 \le A_s^{1-p}R^{-d}\int_D |G|^p\lesssim A_s^{1-p},
 \qquad R^{-d}\int_D |F|\lesssim1 .
\]
By the kernel bound and independent integration in the two variables,
\begin{align*}
 |\Lambda_{i,s_L+s}(b_L,G-G_s,F)|
 &\lesssim \|b_L\|_1 R^{-2d}\int_D|G-G_s|\int_D|F|
 \lesssim |L|A_s^{1-p}.
\end{align*}
The same calculation applies to $(G_s,F-F_s)$. The required sum is
bounded by
\[
 CV\sum_{s\ge1}\big(2^{-s/384}+2^{-(p-1)s/768}\big)
 \lesssim V\big(1+(p-1)^{-1}\big)=p'V .
\]
The only sum that deteriorates as $p\rightarrow1$ is the one coming
from the tails. In particular, the distinguished function $b_L$ has
never been truncated.

\subsection{The stopping argument}
We now return to the radial annuli. Put
$D(\vec x)=|(x_3-x_1,x_3-x_2)|$ and define
\[
 A_j(\vec x)=\one_{\{D(\vec x)\le2^{j-1}\}},\qquad
 \Lambda_j(\vf)=\int_{\R^{3d}}\cK(\vec x)(A_j-A_{j-1})(\vec x)
                        \prod_{i=1}^3 f_i(x_i)\dd\vec x .
\]
The kernel of $\Lambda_j$ is bounded by $C_d2^{-2jd}$ and vanishes
unless $|x_k-x_l|\le2^j$ for all $k,l$. For any finite integer interval
$I$ we have
\begin{equation}\label{eq:good}
 \left|\sum_{j\in I}\Lambda_j(U_1,U_2,U_3)\right|
 \lesssim_d\|U_1\|_2\|U_2\|_2\|U_3\|_\infty .
\end{equation}
Indeed, for $I=[m,n]\cap\Z$ the sum corresponds to the radii
$2^{m-2},2^{n-1}$. The difference of these two truncations is bounded
in absolute value by twice the maximal truncation. Apply
\cite[Corollary~1.3]{Zeng} at $(2,2,1)$ and use
$\|\Omega\|_{L\log L(\sdd)}\lesssim_d\|\Omega\|_\infty$.
We will use \eqref{eq:good} only for the good functions. For these
functions the positions of the exponents in the sparse form are
irrelevant.

Fix a finite interval $I$ and a permutation $\vr$ of $(1,p,p)$,
$1<p\le2$. We localize just one coordinate to $Q$. The support of
the kernels then confines the other two coordinates to $3Q$ at all
scales $j\le s_Q$. Accordingly, set
\[
 \Lambda_Q(\vf)=\sum_{\substack{j\in I\\ j\le s_Q}}
 \Lambda_j(f_1\one_Q,f_2\one_{3Q},f_3\one_{3Q}).
\]
We keep this choice of $x_1$ fixed even when $r_1>1$. This is why
the size of a stopping cube will have to be compared with the distance
to the exceptional set in all three coordinates.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:sparse}]
Our aim is to find pairwise disjoint dyadic subcubes $P\in\cL_Q$
with $\sum_P|P|\le |Q|/2$ such that
\begin{equation}\label{eq:recursion}
 |\Lambda_Q(\vf)|\le C_dp'|Q|\prod_{i=1}^3\nav{f_i}{r_i}{3Q}
                   +\sum_{P\in\cL_Q}|\Lambda_P(\vf)|.
\end{equation}
We may assume $\nav{f_i}{r_i}{3Q}=1$ by homogeneity. If an average
vanishes the assertion holds with $\cL_Q=\varnothing$. Set
\[
 F_1=f_1\one_Q,\quad F_2=f_2\one_{3Q},\quad F_3=f_3\one_{3Q},
 \qquad E=\{x:\max_i M_{r_i}F_i(x)>A_d\}.
\]
Choose $A_d$ so large that
\[
 |E|\le C_d\sum_i A_d^{-r_i}\int|F_i|^{r_i}
 \le 3C_d A_d^{-1}|3Q|\le |Q|/2.
\]
A stopping rule using only the size of the averages does not
directly compare cubes encountered in different coordinates.
We use a Whitney decomposition of the same exceptional set for all
three functions.
Let $\cL$ consist of the maximal dyadic cubes $L$ satisfying
$9L\subset E$. They cover the open set $E$ up to boundaries. For
$y\in L$, the inclusion $9L\subset E$ and its failure for the parent
give
\begin{equation}\label{eq:whitney}
 4\ell(L)\le\dist_\infty(y,E^c)\le10\ell(L).
\end{equation}
Indeed $9L$ extends $4\ell(L)$ beyond each face of $L$, while the
ninefold dilate of its parent has half side length $9\ell(L)$.
For $h\ge\ell(L)$ a cube of side $O_d(h)$ contains both
$B(c_L,C_dh)$ and a point of $E^c$. Consequently
\begin{equation}\label{eq:localF}
 h^{-d}\int_{B(c_L,C_d h)}|F_i|^{r_i}\lesssim_d 1 .
\end{equation}
Replace each $F_i$ on $L$ by its mean. Thus
\[
 G_i=F_i\one_{E^c}+\sum_{L\in\cL}\av{F_i}{L}\one_L,\qquad
 b_{i,L}=(F_i-\av{F_i}{L})\one_L,\qquad B_i=\sum_L b_{i,L}.
\]
By differentiation and \eqref{eq:localF},
\[
 F_i=G_i+B_i,\quad \|G_i\|_\infty\lesssim_d1,\quad
 \int b_{i,L}=0,\quad \|b_{i,L}\|_1\le2\int_L |F_i|\lesssim_d |L|.
\]
The supports of $G_i$ and $F_i$ have measure $O_d(|Q|)$. Since
$\ell(L)<\ell(Q)$, each $L$ meeting $Q$ is contained in $Q$ up to
boundaries. In particular, $G_1,B_1$ are supported in $Q$. Put
$\cL_Q=\{P\in\cL:P\subset Q\}$. For $x_1\in P$ and $j\le s_P$
the other variables already lie in $3P\subset3Q$. We can therefore
subtract the child forms by restricting $x_1$ alone. For
$\supp U_1\subset Q$ write
\[
 \mathcal R_Q(\vec U)=\sum_{\substack{j\in I\\j\le s_Q}}
 \left(\Lambda_j(\vec U)-
  \sum_{\substack{P\in\cL_Q\\ j\le s_P}}
    \Lambda_j(U_1\one_P,U_2,U_3)\right).
\]
The support observation and \eqref{eq:good} give, respectively,
\begin{align}
 \mathcal R_Q(\vec F)
 &=\Lambda_Q(\vf)-\sum_{P\in\cL_Q}\Lambda_P(\vf),\label{eq:remainder}\\
 |\mathcal R_Q(\vec G)|
 &\lesssim_d |Q|+\sum_{P\in\cL_Q}
 \|G_1\one_P\|_2\|G_2\one_{3P}\|_2\|G_3\one_{3P}\|_\infty
 \lesssim_d |Q| .\notag
\end{align}
The second line follows by applying \eqref{eq:good} to the top interval
and separately to each subinterval.

The order in which we write the difference matters. If the original
function with exponent one were left in a second position, we would
have no $L^p$ control of it in \eqref{eq:local}. We therefore remove
it first. Choose $\pi=(i_1,i_2,i_3)$ with $r_{i_1}=1$, and write
$\mathcal R_Q^\pi(U,V,W)$ for $\mathcal R_Q$ with $U,V,W$ in
these positions. Then
\begin{align*}
 \mathcal R_Q(\vec F)-\mathcal R_Q(\vec G)
 &=\mathcal R_Q^\pi(B_{i_1},F_{i_2},F_{i_3})\\
 &\quad+\mathcal R_Q^\pi(G_{i_1},B_{i_2},F_{i_3})\\
 &\quad+\mathcal R_Q^\pi(G_{i_1},G_{i_2},B_{i_3}).
\end{align*}
The two entries other than $B_{i_k}$ in each term are bounded good
functions or original functions of exponent $p$. Denote them by $G,F$.
They satisfy \eqref{eq:local} by \eqref{eq:localF}.

\medskip
\noindent\textit{Moving the cutoff to the bad cube.}
To use \eqref{eq:sum} we must restrict $j$ by the scale of the cube
in the bad position, whereas the child forms were removed according
to $x_1$. Fix $b_{i,L}$ in one of the three differences. On the
support of the integrand, $x_i\in L$, $x_1\in Q$ and
$|x_i-x_1|\le2^j$. The multiplier from the subtraction is
\[
 m_j(x_1)=1-\sum_{\substack{P\in\cL_Q\\2^j\le\ell(P)}}\one_P(x_1).
\]
The key observation is that \eqref{eq:whitney} expresses both cube
sizes in terms of the same $1$-Lipschitz function
$d_E(x)=\dist_\infty(x,E^c)$. If $2^j\le\ell(L)/8$, then
\[
 d_E(x_1)\ge d_E(x_i)-2^j\ge4\ell(L)-2^j>0.
\]
The cube $P\in\cL$ containing $x_1$ belongs to $\cL_Q$, and
$10\ell(P)\ge4\ell(L)-2^j>10\cdot 2^j$. Thus $m_j(x_1)=0$.
If $2^j\ge8\ell(L)$ and $m_j(x_1)=0$, then for some $P\ni x_1$,
\[
 4\cdot 2^j\le4\ell(P)\le d_E(x_1)
 \le d_E(x_i)+2^j\le10\ell(L)+2^j,
\]
a contradiction. We conclude that
\[
 |m_j(x_1)-\one_{\{j>s_L\}}|
 \le\one_{\{\ell(L)/8<2^j<8\ell(L)\}}
\]
almost everywhere on the relevant support.
For any $h\ge\ell(L)$ a kernel of size $O_d(h^{-2d})$ supported
where $\max(|t|,|u|)\lesssim_d h$ contributes at most
\begin{equation}\label{eq:error}
 C\|b_{i,L}\|_1
 \left(h^{-d}\int_{B(c_L,C_dh)}|G|\right)
 \left(h^{-d}\int_{B(c_L,C_dh)}|F|\right)
 \lesssim_d |L|.
\end{equation}
This follows from \eqref{eq:local} and H\"older's inequality.
Apply \eqref{eq:error} with $h=\ell(L)$ at the bounded number of
intermediate scales. The total error for $L$ is $O_d(|L|)$.

There is one more change of cutoff. A comparison of the two kernels
at each scale would lose the length of the interval. Summing the
cutoffs first avoids this loss.
If $I_L=I\cap(s_L,s_Q]$ is nonempty, write $m=\min I_L$, $n=\max I_L$.
The exact difference of the two sums of cutoffs is
\begin{align*}
 \sum_{j\in I_L}\big[(A_j-A_{j-1})-(B_{i,j}-B_{i,j-1})\big]
   &=(A_n-B_{i,n})-(A_{m-1}-B_{i,m-1}).
\end{align*}
Since $D(\vec x)\simeq\max(|t|,|u|)$, each $A_k-B_{i,k}$ vanishes
unless $c2^k\le\max(|t|,|u|)\le C2^k$. On that set
$|\cK|\lesssim_d2^{-2kd}$. Both $2^n$ and $2^{m-1}$ are at least
$\ell(L)$. Applying \eqref{eq:error} at these two scales gives another
$O_d(|L|)$ error, independently of the length of $I_L$.
By \eqref{eq:sum}, with $V=C_d|Q|$ and a dimensional rescaling
of $b_{i,L}$, each of the three differences is bounded by
\[
 C_d\sum_{L\in\cL}|L|
   +\sum_{L\in\cL}\sum_{j>s_L}|\Lambda_{i,j}(b_{i,L},G,F)|
 \lesssim_d p' |Q|.
\]
At each of the finitely many original scales the expansions are
absolutely integrable since $\sum_L\|b_{i,L}\|_1\lesssim_d |Q|$.
The new sums converge absolutely by \eqref{eq:sum}. We may now
restore the normalization in \eqref{eq:remainder}, which proves
\eqref{eq:recursion}.

\medskip
\noindent\textit{Iteration.} Choose a dyadic grid with a cube $Q_0$
containing all supports and with $s_{Q_0}\ge\max I$.
Iterate \eqref{eq:recursion} from $Q_0$. Cubes $Q$ with
$s_Q<\min I$ give zero. For the resulting tree $\mathcal T$,
\[
 \left|\sum_{j\in I}\Lambda_j(\vf)\right|
 \le C_dp'\sum_{Q\in\mathcal T}|Q|\prod_{i=1}^3\nav{f_i}{r_i}{3Q}.
\]
The sets $E_{3Q}=Q\setminus\bigcup_{P\in\cL_Q}P$ are disjoint and
$|E_{3Q}|\ge |Q|/2=\eta|3Q|$. This proves the bound for full annuli.

An arbitrary radial interval leaves at most two partial annuli.
At each such scale partition the $x_1$-space into cubes $P$ of side
$2^j$. The contribution is bounded by
\[
 C_d\sum_P 2^{-2jd}\int_P|f_1|\int_{3P}|f_2|\int_{3P}|f_3|
 \lesssim_d\sum_P|3P|\prod_i\nav{f_i}{1}{3P}
 \le \cA_{\vr}(\vf)
\]
since the disjoint $P$ witness
sparsity. For $p>2$ use the result with exponent $2$, monotonicity
of averages and $2\le2p'$.

It remains to pass to the principal value.
By \cite[Theorem~1.1 and Corollary~1.3]{Zeng}, the truncations
converge almost everywhere as $\eps\rightarrow0$ and $A\rightarrow\infty$,
and
\[
 \left\|\sup_{0<\eps<A<\infty}
 |\Tcut(f_1,f_2)|\right\|_1
 \lesssim_d \|\Omega\|_\infty\|f_1\|_2\|f_2\|_2.
\]
Here we use the fact that the inputs are compactly supported
to remove the outer truncation.
Since $f_3\in L^\infty_c(\rd)$, dominated convergence gives
\[
 \pairing{\To(f_1,f_2)}{f_3}
 =\lim_{\substack{\eps\rightarrow0\\A\rightarrow\infty}}
 \pairing{\Tcut(f_1,f_2)}{f_3}.
\]
The desired estimate follows from \eqref{eq:sparse}.
\end{proof}

% ----------------------------------------------------------------------
\section{Separating the two radii}\label{sec:gap}
We turn to Proposition~\ref{prop:gap}. In the coordinates
$(y,t,u)$ of Section~\ref{sec:stop} the dependence on $y$ is entirely
in $b_L(y)G(y+t)F(y+u)$. This suggests using the cancellation of
$b_L$ on the product of the other two functions. When both factors have low frequency,
their product varies little on $L$. At high frequencies we need to
estimate a convolution at points of $L$ where the mass of $b_L$
may concentrate.

To see which convolutions arise, write $t=Rr\theta$, $u=Sv\omega$,
where the radii $r,v$ are comparable to one and $S\le R$. Then
\[
 R^{2d}K_i(Rr\theta,Sv\omega)
 =r^{-2d}K_i\big(\theta,(S/R)(v/r)\omega\big).
\]
For fixed $S/R$, a Fourier mode in $\log(v/r)$ is a product
$r^{-i\tau}v^{i\tau}$. This is the reason for using logarithmic
coordinates. As in \cite[Section~4]{Cen}, the two radial integrations
can now be treated separately. In higher dimensions the coefficient
of each mode is still a function of $(\theta,\omega)$. Parseval gives
square summability of its $L^2$ norm, with no gain in $\tau$.
We therefore need a convolution estimate uniform in this modulation.
We use $\wh G(\xi)=\int G(x)e^{-ix\cdot\xi}\dd x$ and write
$U_R(x)=R^{-d}U(x/R)$. Fix a radial $\varphi\in C^\infty_c(\rd)$
with $\one_{B(0,1)}\le\varphi\le\one_{B(0,2)}$, and define
\[
 \wh{P_{R,B}G}(\xi)=\varphi(R\xi/B)\wh G(\xi),\qquad
 D_{R,B}=I-P_{R,B}.
\]
Given $a\in C^\infty_c((0,\infty))$, $\tau\in\R$ and
$\psi\in L^2(\sd)$, put
\[
 H(x)=a(|x|)|x|^{i\tau}\psi(x/|x|).
\]
Here $\psi$ will be an angular section of a Fourier coefficient.
Surface measure on $\mathbb S^0$ is counting measure. Since only the
mass of $b_L$ is known, the relevant estimate is suggested by
\[
 \left|\int_L b_L(y)U_L(y)\dd y\right|
 \le |L|\sup_L|U_L|,\qquad
 \sum_L |L|\sup_L|U_L|
 \le V^{1/2}\left(\sum_L|L|\sup_L|U_L|^2\right)^{1/2}.
\]
The following bound for the square sum will be proved in
Section~\ref{sec:sampling}.
\begin{lem}\label{lem:sampling}
Let $B\ge2$, $\rho=B^{-1/8}$, and let $\cL$ be a family of pairwise
disjoint cubes with $\sum_{L\in\cL}|L|\le V$. Assign to each $L$ a
dyadic number $R_L$ such that $\ell(L)\le B^{-2}R_L$. Then
\begin{equation}\label{eq:sampling}
 \sum_{L\in\cL}|L|\sup_{y\in L}
 |(H_{R_L}*D_{R_L,B}G)(y)|^2
 \lesssim \rho^{1/3}\|\psi\|_2^2
 \big(\|G\|_2^2+V^{1/2}\|G\|_4^2\big)
\end{equation}
for $G\in L^2(\rd)\cap L^4(\rd)$. The bound is uniform in $\tau$ and
the implicit constant depends only on $d,a,\varphi$.
\end{lem}

For $|G|\le1$ supported on a set of measure at most $V$, the
quantity in parentheses in \eqref{eq:sampling} is at most $2V$.
Taking the square root and using the preceding mass bound gives a
gain of $\rho^{1/6}$, provided we can sum the angular norms in squares.

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
We first arrange that $S/R$ be independent of $L$. With this
choice all cubes at the given ratio will have the same angular
coefficients, as required by Lemma~\ref{lem:sampling}.
Set $\beta(r)=\chi(r)-\chi(2r)$, so $\supp\beta\subset[1/8,1/2]$.
For $j=s_L+s$ let $R=2^j$. The identities
\begin{align*}
 B_{i,j}-B_{i,j-1}
 &=\beta(|t|/R)\chi(|u|/R)+\chi(2|t|/R)\beta(|u|/R),\\
 \chi(v)&=\sum_{m\ge0}\beta(2^m v)\qquad(v>0)
\end{align*}
reduce the proof, after interchanging $t,u$ in the second term, to
\[
 I_L(G,F)=\int b_L(y)K_i(t,u)\beta(|t|/R)\beta(|u|/S)
               G(y+t)F(y+u)\dd y\dd t\dd u ,
\]
where $S=\lambda R$, $\lambda=2^{-m}$, $m\ge0$ in the first sum and $m\ge1$ in the second. By size,
\[
 |I_L(G,F)|\lesssim |L|R^{-2d}R^dS^d=\lambda^d|L|,
 \qquad \sum_{m>s/2}\sum_L |I_L(G,F)|\lesssim 2^{-ds/2}V .
\]
For bounded $s$ this size estimate suffices. Assume $s\ge4$ and
fix $0\le m\le s/2$. The shorter radius still satisfies
$S/\ell(L)=2^{s-m}\ge2^{s/2}$. We take the largest common cutoff
$B$ allowed by this lower bound and the condition
$\ell(L)\le B^{-2}S$ in Lemma~\ref{lem:sampling}, namely
\[
 B=2^{s/4},\qquad \rho=B^{-1/8},\qquad
 \frac{\ell(L)}R\le\frac{\ell(L)}S=2^{m-s}\le B^{-2}.
\]
We separate the term with two low frequencies and keep a full
bounded factor in the term where $G$ has high frequency.
\begin{align}\label{eq:split}
 I_L(G,F)={} I_L(P_{R,B}G,P_{S,B}F)
       +I_L(D_{R,B}G,F)
   +I_L(P_{R,B}G,D_{S,B}F).
\end{align}
The first term is the only one in which we use the cancellation
of $b_L$.
For $U=P_{R,B}G$ and $V_0=P_{S,B}F$, the rescaled convolution kernels
give
\[
 \|U\|_\infty+\|V_0\|_\infty\lesssim1,\qquad
 \|\nabla U\|_\infty\lesssim B/R,\qquad
 \|\nabla V_0\|_\infty\lesssim B/S .
\]
Using $\int b_L=0$ before taking absolute values gives
\begin{align*}
 \left|\int b_L(y)U(y+t)V_0(y+u)\dd y\right|
 &\le\int_L|b_L(y)|
 |U(y+t)V_0(y+u)-U(c_L+t)V_0(c_L+u)|\dd y\\
 &\lesssim |L|B\ell(L)/S .
\end{align*}
Thus $|I_L(U,V_0)|\lesssim\lambda^d |L|\,2^{-s/4}$.

\medskip
\noindent\textit{The first high-frequency term.}
For $I_L(D_{R,B}G,F)$ we want to use Parseval on $F$ and
Lemma~\ref{lem:sampling} on $G$. To this end we make the separation
of variables above precise.
Use polar coordinates $t=Rr\theta$, $u=Sv\omega$. Homogeneity yields
\begin{equation}\label{eq:log}
 R^{2d}K_i(Rr\theta,Sv\omega)
  =r^{-2d}\Phi_\lambda(\theta,\omega,\log v-\log r),\qquad
 \Phi_\lambda(\theta,\omega,z)=K_i(\theta,\lambda e^z\omega).
\end{equation}
In particular $|\Phi_\lambda|\lesssim1$ uniformly in $\lambda$. Choose
$A_0$ so that the logarithms of all radii in $\supp\beta$ and all
their differences lie in $J=(-A_0,A_0)$. With $\kappa=\pi/A_0$ put
\[
 c_n(\theta,\omega)=\frac1{2A_0}\int_J
 \Phi_\lambda(\theta,\omega,z)e^{-in\kappa z}\dd z .
\]
Parseval gives
\begin{equation}\label{eq:coeff}
 \sum_{n\in\Z}\sphint\|c_n(\cdot,\omega)\|_2^2\dd\varsigma(\omega)
 =\frac1{2A_0}\int_{\sd\times\sd}\int_J
    |\Phi_\lambda|^2\dd z\dd\varsigma(\theta)\dd\varsigma(\omega)\lesssim1 .
\end{equation}
This is also the sum of $\|c_n(\theta,\cdot)\|_2^2$ integrated in
$\theta$. If $J_0=\log[1/8,1/2]$, then
\[
 \int_{J_0^2}|h(v_0-r_0)|^2\dd r_0\dd v_0
 \le |J_0|\int_J|h(z)|^2\dd z .
\]
Consequently the partial sums of $\sum_n c_ne^{in\kappa z}$ converge
in $L^2$ after substitution in \eqref{eq:log} on the two radial
supports and the two spheres. The calculations below apply first to
finite sums. Boundedness of the other factors and the mass bound on $b_L$ allow
passage to the limit for each $L$, followed by Fatou's lemma.
As $e^{in\kappa(\log v-\log r)}=r^{-in\kappa}v^{in\kappa}$,
the two factors are
\begin{align*}
 H_{n,\omega}(w)&=\beta(|w|)|w|^{-2d-in\kappa}
                        c_n(-w/|w|,\omega),\\
 F_{n,\omega,S}(y)&=\int_0^\infty
         \beta(v)v^{d-1+in\kappa}F(y+Sv\omega)\dd v .
\end{align*}
The Jacobian in \eqref{eq:log} contributes $R^dS^d/R^{2d}=\lambda^d$.
Changing $t$ to $-t$ in the convolution gives
\begin{align}\label{eq:factor}
 I_L(D_{R,B}G,F)
 =\lambda^d\int_L b_L(y)\sum_n\sphint
 [(H_{n,\omega})_R*D_{R,B}G](y) F_{n,\omega,S}(y)\dd\varsigma(\omega)\dd y.
\end{align}
This accounts for the sign of the first argument of $c_n$.
For each $y,\omega$, up to null sets, the change $v=e^z$ identifies
the second factor with a Fourier coefficient on $J$. Hence
\begin{align*}
 \sum_n|F_{n,\omega,S}(y)|^2
 &=2A_0\int_J|\beta(e^z)e^{dz}F(y+Se^z\omega)|^2\dd z
 \lesssim1 .
\end{align*}
Put $U_{n,\omega,L}=(H_{n,\omega})_R*D_{R,B}G$.
In \eqref{eq:factor} we apply Cauchy--Schwarz in $(n,\omega)$
at fixed $y$, so that Parseval controls the second factor
before we take the supremum over $y\in L$ in the first.
Using $\|b_L\|_1\le |L|$ and Cauchy--Schwarz in $L$, we obtain
\begin{align*}
 \sum_L |I_L(D_{R,B}G,F)|
 &\lesssim\lambda^d\sum_L |L|
   \left(\sum_n\sphint\sup_{y\in L}|U_{n,\omega,L}(y)|^2
                          \dd\varsigma(\omega)\right)^{1/2}\\
 &\le\lambda^d C V^{1/2}
   \left(\sum_n\sphint\sum_L |L|\sup_{y\in L}|U_{n,\omega,L}(y)|^2
                    \dd\varsigma(\omega)\right)^{1/2}.
\end{align*}
For fixed $n,\omega$ the inner sum is precisely the one in
\eqref{eq:sampling}, with $R_L=2^{s_L+s}$, $a(r)=\beta(r)r^{-2d}$
and $\tau=-n\kappa$. It is bounded by
\[
 C\rho^{1/3}\|c_n(\cdot,\omega)\|_2^2
      \big(\|G\|_2^2+V^{1/2}\|G\|_4^2\big).
\]
The constant is independent of $n$, so \eqref{eq:coeff} gives
\begin{align*}
 \sum_L |I_L(D_{R,B}G,F)|
 &\lesssim \lambda^d V^{1/2}\rho^{1/6}
      (\|G\|_2^2+V^{1/2}\|G\|_4^2)^{1/2}
 \lesssim\lambda^d V\rho^{1/6}.
\end{align*}

\medskip
\noindent\textit{The second high-frequency term.}
One point prevents a literal interchange of $G$ and $F$ in the
preceding argument. In the last term of \eqref{eq:split},
$P_{R,B}G$ varies with $L$, while Lemma~\ref{lem:sampling} must
act on a single function at every scale. We apply it to $F$ and use
only the uniform $L^\infty$ bound for $P_{R,B}G$ in Parseval.
The factor $r^{-2d}$ now stays with the first radial integral. Put
\begin{align*}
 G_{n,\theta,R}(y)&=\int_0^\infty
 \beta(r)r^{-d-1-in\kappa}P_{R,B}G(y+Rr\theta)\dd r,\\
 J_{n,\theta}(w)&=\beta(|w|)|w|^{in\kappa}c_n(\theta,-w/|w|).
\end{align*}
Then
\begin{align*}
 I_L(P_{R,B}G,D_{S,B}F)
 &=\lambda^d\int_L b_L(y)\sum_n\sphint G_{n,\theta,R}(y)
    [(J_{n,\theta})_S*D_{S,B}F](y)\dd\varsigma(\theta)\dd y,\\
 \sum_n|G_{n,\theta,R}(y)|^2
 &=2A_0\int_J|\beta(e^z)e^{-dz}P_{R,B}G(y+Re^z\theta)|^2\dd z
 \lesssim1 .
\end{align*}
Lemma~\ref{lem:sampling} at scale $S$ with $a=\beta$ and $\tau=n\kappa$
now gives
\[
 \sum_L|I_L(P_{R,B}G,D_{S,B}F)|
 \lesssim\lambda^d V^{1/2}\rho^{1/6}
 (\|F\|_2^2+V^{1/2}\|F\|_4^2)^{1/2}\lesssim\lambda^d V\rho^{1/6}.
\]
Combining the three terms of \eqref{eq:split} and summing in $m$
gives
\[
 \sum_L|\Lambda_{i,s_L+s}(b_L,G,F)|
 \lesssim V\left[2^{-ds/2}+
     \sum_{0\le m\le s/2}2^{-md}\big(2^{-s/4}+\rho^{1/6}\big)\right]
 \lesssim 2^{-s/192}V ,
\]
since $\rho^{1/6}=B^{-1/48}=2^{-s/192}$.
\end{proof}

% ----------------------------------------------------------------------
\section{Proof of the sampling lemma}\label{sec:sampling}
The sampling points and scales may vary with $L$, and the bound
must be uniform in $\tau$. Since $\psi$ is only in $L^2(\sd)$,
we use radial oscillation. The derivative of the phase in
$\log|x|$ is $\tau-x\cdot R\xi$, so at $|R\xi|\simeq T$
we need only retain a thin slab about $x\cdot R\xi=\tau$.

The location of this slab explains the two parts of the proof. When
$|\tau|$ is comparable to $T$ the slab may be far from the origin,
and we localize in small spatial boxes. When $|\tau|\ll\rho T$, the
slab lies near a hyperplane through the origin. Its angular projection
can then be chosen independently of $R$. This is essential because
there are infinitely many shells in the latter range.

\begin{proof}[Proof of Lemma~\ref{lem:sampling}]
Constants below may depend on $d,a,\varphi$.
It suffices to work with a finite family and arbitrary $y_L\in L$,
since each convolution is continuous by continuity of translations
in $L^2$. For a family $(F_R)_R$ write
\[
 \|F\|_{[R]}^2=\sum_{R_L=R}|L|\,|F(y_L)|^2,\qquad
 \samp{(F_R)_R}^2=\sum_{R\in 2^\Z}\|F_R\|_{[R]}^2 .
\]
We shall use two elementary bounds for these samples. The first
allows a loss in $T$ and will be used where repeated integration by
parts is available. The second exploits small spatial support and
is independent of $T$.
For $T\ge1$ and $\supp\wh F\subset B(0,2T/R)$,
\begin{equation}\label{eq:sampleball}
 \|F\|_{[R]}^2\lesssim T^d\|F\|_2^2 .
\end{equation}
If $U\in L^2$ is supported in $B(z,C\rho)$, then, uniformly in $z$,
\begin{equation}\label{eq:smallbox}
 \|U_R*F\|_{[R]}^2\lesssim_C\rho^d\|U\|_2^2\|F\|_2^2 .
\end{equation}
To prove \eqref{eq:sampleball}, choose a Schwartz function
$\zeta$ with $\wh\zeta=1$ on $B(0,2)$.
Since $F=\zeta_{R/T}*F$, Cauchy--Schwarz gives
\[
 |F(y_L)|^2\lesssim (T/R)^d\int_{\rd}
 (1+T|y_L-x|/R)^{-d-1}|F(x)|^2\dd x .
\]
For $w\in L$ and $R_L=R$ we have $|w-y_L|\lesssim R$. Hence
\begin{align*}
 \sum_{R_L=R}|L|(1+T|y_L-x|/R)^{-d-1}
 &\lesssim \sum_{R_L=R}\int_L(1+|w-x|/R)^{-d-1}\dd w\\
 &\lesssim R^d .
\end{align*}
This proves \eqref{eq:sampleball}. For the second estimate,
\[
 |U_R*F(y_L)|^2
 \le R^{-d}\|U\|_2^2\int_{|x-y_L+Rz|\le C\rho R}|F(x)|^2\dd x .
\]
For fixed $x$, each contributing $L$ lies in $B(x+Rz,C'\rho R)$
since $\ell(L)\le B^{-2}R\le\rho R$. Their total measure is at most
$C''(\rho R)^d$. Fubini gives \eqref{eq:smallbox}.

Fix an annulus $\mathcal U=\{x:c_a\le |x|\le C_a\}$ containing
$\supp H$. We may dispose of bounded $B$ by a maximal estimate that
will also be useful at the highest frequencies.
Writing $h=R/B$ and summing over dyadic annuli, we have
\[
 |P_{R,B}G(x)|\lesssim\int h^{-d}(1+|x-z|/h)^{-d-1}|G(z)|\dd z
 \lesssim\sum_{j\ge0}2^{-j}MG(x).
\]
Thus $|D_{R,B}G|\lesssim MG$ almost everywhere. If $\rho$ is bounded
below, then for $R=R_L$,
\[
 |H_R*D_{R,B}G(y_L)|\lesssim
 R^{-d/2}\|\psi\|_2\left(\int_{B(y_L,C_aR)}|MG|^2\right)^{1/2}
 \lesssim\|\psi\|_2\inf_L M_2(MG).
\]
The squared sample norm is therefore at most
$C\|\psi\|_2^2 V^{1/2}\|M_2(MG)\|_4^2
 \lesssim\|\psi\|_2^2 V^{1/2}\|G\|_4^2$.

\medskip
\noindent\textit{Radial integration by parts.}
Suppose from now on that $\rho$ is small. Since $D_{R,B}$ vanishes
on $|R\xi|\le B$, there is no low-frequency contribution. On the
shell
\[
 \Gamma_{R,T}=\{\xi:T\le|R\xi|<2T\},\qquad T=2^kB,\quad k\ge0,
\]
use $x=e^u\theta$ and set $\Psi(u)=\tau u-e^u\theta\cdot R\xi$.
Then
\[
 \Psi'(u)=\tau-x\cdot R\xi,\qquad
 |\Psi^{(j)}(u)|\lesssim_j T\quad(j\ge2,\ x\in\mathcal U).
\]
We will apply integration by parts to two different partitions.
For both it suffices to bound the sum of the errors at each fixed
frequency.
Let $(b_\lambda)_\lambda$ be smooth cutoffs of bounded overlap on
$\mathcal U$, with $|\partial_u^j b_\lambda(e^u\theta)|\lesssim_j\rho^{-j}$.
For a given $\xi$, take any subcollection $\mathcal I(\xi)$ such that
\[
 |\tau-x\cdot R\xi|\ge c\rho T
 \quad\text{on }\mathcal U\cap\supp b_\lambda,\quad
 \lambda\in\mathcal I(\xi).
\]
For every positive integer $N$ we have
\begin{equation}\label{eq:ibp}
 \sum_{\lambda\in\mathcal I(\xi)}|\wh{b_\lambda H}(R\xi)|
 \lesssim_N(\rho^2T)^{-N}\|\psi\|_2 .
\end{equation}
Indeed, put $A_\lambda(u,\theta)=a(e^u)e^{du}b_\lambda(e^u\theta)$
and $\mathcal D_\Psi A=\partial_u(A/\Psi')$. On the indicated supports,
\[
 \big|\partial_u^j(1/\Psi')\big|
 \lesssim_j\sum_{m=0}^j\frac{T^m}{(\rho T)^{m+1}}
 \lesssim_j(\rho T)^{-1}\rho^{-j}.
\]
Leibniz' rule and induction give
$|\partial_u^j\mathcal D_\Psi^N A_\lambda|
 \lesssim_{j,N}\rho^{-j}(\rho^2T)^{-N}$.
Integrating by parts only in $u$ yields
\begin{align*}
 \sum_{\lambda\in\mathcal I(\xi)}|\wh{b_\lambda H}(R\xi)|
 &\le \sphint|\psi(\theta)|
 \int_{\log c_a}^{\log C_a}\sum_{\lambda\in\mathcal I(\xi)}
 |\mathcal D_\Psi^N A_\lambda(u,\theta)|\dd u\dd\varsigma(\theta)\\
 &\lesssim_N(\rho^2T)^{-N}\|\psi\|_2 .
\end{align*}
To pass from this multiplier bound to the samples we first sum in
$R$. This order exploits the disjoint frequency supports at fixed $T$
before paying the factor $T^{d/2}$ in \eqref{eq:sampleball}.
Suppose $\wh{E_{R,T}}=m_{R,T}\one_{\Gamma_{R,T}}\wh G$, with
$|m_{R,T}|\lesssim_N(\rho^2 T)^{-N}\|\psi\|_2$. For fixed $T$ the
shells $\Gamma_{R,T}$ are disjoint as $R$ runs through $2^\Z$. Thus
\begin{align}
 \samp{\Big(\sum_T E_{R,T}\Big)_R}
 &\le \sum_T\Big(\sum_R\|E_{R,T}\|_{[R]}^2\Big)^{1/2}\notag\\
 &\lesssim_N\|\psi\|_2\|G\|_2
       \sum_{k\ge0}(2^kB)^{d/2}(\rho^2 2^kB)^{-N}
 \lesssim B^{-1}\|\psi\|_2\|G\|_2 .\label{eq:discard}
\end{align}
Indeed, $\rho^2B=B^{3/4}$, so $N>d+4$ suffices. This is where we
use that $\rho$ is much larger than $B^{-1/2}$.
The same argument applies if each $m_{R,T}$ is multiplied by a
uniformly bounded symbol. All frequency decompositions can first be truncated. For
each $R$ convergence at the sample points follows from
$\|H_R*F\|_\infty\le\|H_R\|_2\|F\|_2$.

\medskip
\noindent\textit{The intermediate shells.}
On a shell where the slab meets $\mathcal U$ we must have
$|\tau|\lesssim T$. Once $\rho T$ dominates $|\tau|$, we can treat
all remaining shells together. This suggests the split
\[
 W=C_0(B+|\tau|)/\rho,\qquad
 D_{R,B}=(P_{R,W}-P_{R,B})+D_{R,W},
\]
where $C_0$ is a sufficiently large constant. For the first term let
$\wh{G_{R,T}}=\one_{\Gamma_{R,T}}
 (\varphi(R\xi/W)-\varphi(R\xi/B))\wh G(\xi)$. Only $B\le T\le 2W$
occur. On each of these shells a change of $x$ by $O(\rho)$ changes
$x\cdot R\xi$ by $O(\rho T)$. This fixes the size of the boxes.
Take a boundedly overlapping partition of unity $(b_j)_j$ on
$\mathcal U$ subordinate to balls $B(z_j,C\rho)$, $z_j\in\rho\Z^d$,
with $|\partial^\alpha b_j|\lesssim_\alpha\rho^{-|\alpha|}$. Put
\[
 H_j=b_jH,\qquad
 \wh{\Pi_j F}(\xi)=\one_{\{|\tau-z_j\cdot R\xi|\le C_1\rho T\}}
                      \wh F(\xi).
\]
The projections depend on $R,T$. For $C_1>2C+1$ and
$\xi\in\Gamma_{R,T}$ outside the indicated slab,
\[
 |\tau-x\cdot R\xi|\ge|\tau-z_j\cdot R\xi|-2C\rho T
 \ge\rho T,\qquad x\in\supp b_j\cap\mathcal U.
\]
By \eqref{eq:ibp}--\eqref{eq:discard} we may discard the sum involving
$I-\Pi_j$ at a cost of $O(B^{-1}\|\psi\|_2\|G\|_2)$.
For fixed $\xi\in\Gamma_{R,T}$ the admissible $z_j$ lie in a slab of
width $O(\rho)$ in a fixed ball. Since the $\rho$-grid cells have
volume $\rho^d$, there are $O(\rho^{1-d})$ such centers. Hence
\[
 \sum_j\|\Pi_jG_{R,T}\|_2^2\lesssim \rho^{1-d}\|G_{R,T}\|_2^2,
 \qquad \sum_j\|H_j\|_2^2\lesssim\|\psi\|_2^2.
\]
The support gain $\rho^{d/2}$ in \eqref{eq:smallbox} now
outweighs the multiplicity loss $\rho^{(1-d)/2}$. More precisely,
\begin{align*}
 \Big\|\sum_j(H_j)_R*\Pi_jG_{R,T}\Big\|_{[R]}
 &\lesssim\rho^{d/2}\sum_j\|H_j\|_2\|\Pi_jG_{R,T}\|_2\\
 &\lesssim\rho^{1/2}\|\psi\|_2\|G_{R,T}\|_2 .
\end{align*}
A nonempty slab on the shell forces $|\tau|\lesssim T$. Thus
\[
 c(B+|\tau|)\le T\le 2C_0(B+|\tau|)/\rho,
 \qquad \sum_R\|G_{R,T}\|_2^2\lesssim\|G\|_2^2.
\]
The number of surviving values of $T$ is thus
$O(1+\log(1/\rho))$ even for arbitrarily large $|\tau|$.
Taking the square sum in $R$ and then summing in $T$ gives
\begin{equation}\label{eq:middle}
 \samp{\big(H_R*(P_{R,W}-P_{R,B})G\big)_R}
 \lesssim \big[\rho^{1/2}(1+\log(1/\rho))+B^{-1}\big]\|\psi\|_2\|G\|_2 .
\end{equation}

\medskip
\noindent\textit{Summing the high frequencies.}
The preceding gain is independent of $T$, so summing over
all shells meeting the support of the multiplier of $D_{R,W}$
by the triangle inequality would diverge. On the support
of $D_{R,W}$, however,
\[
 |\tau|\le \rho|R\xi|/C_0,\qquad
 |\tau-x\cdot R\xi|\lesssim\rho|R\xi|
 \quad\Longrightarrow\quad
 |(x/|x|)\cdot\xi|\lesssim\rho|\xi|,\quad x\in\mathcal U .
\]
The last condition involves only directions. We use it to move the
frequency projections outside the choice of scale.
Take a smooth partition $(\chi_\nu)_\nu$ on $\sd$ supported in caps
of radius $C\rho$ about $\rho$-separated directions $e_\nu$. Put
$\psi_\nu=\chi_\nu\psi$ and
$H_\nu(x)=H(x)\chi_\nu(x/|x|)$. Choose homogeneous multipliers $P_\nu$
whose symbols $p_\nu$ satisfy
\[
 \one_{\{|e_\nu\cdot\xi|\le C_2\rho|\xi|\}}
 \le p_\nu(\xi)\le
 \one_{\{|e_\nu\cdot\xi|\le C_3\rho|\xi|\}}\qquad(\xi\ne0),
\]
where $C_3>C_2$ are sufficiently large. For $d=1$ take $P_\nu=0$.
If $|R\xi|\ge W$ and $p_\nu(\xi)\ne1$, then on $\supp H_\nu$,
\[
 |\tau-x\cdot R\xi|
 \ge c_a(C_2-C)\rho|R\xi|-|\tau|
 \gtrsim\rho |R\xi| .
\]
The angular cutoffs have zero radial derivatives. Thus
\eqref{eq:ibp}--\eqref{eq:discard} apply to the sum with $I-P_\nu$.
In dimension one this finishes the high-frequency estimate.
In higher dimensions the part still to be estimated is
\[
 \sum_\nu (H_\nu)_R*D_{R,W}P_\nu G .
\]
The support of $(H_\nu)_R$ has length $O(R)$ along $e_\nu$ and
width $O(\rho R)$ in the transverse directions. As
$\ell(L)\le B^{-2}R\le\rho R$, the same dimensions suffice to cover
both $L$ and $y_L-R\supp H_\nu$ when $R=R_L$. This is why a maximal
operator over boxes of a single eccentricity suffices.
Let $M_\nu$ be the maximal operator over translates and dilates
of a box with side lengths $1,\rho,\ldots,\rho$ and long axis
$e_\nu$. By a linear change of variables, $M_\nu$ is of weak
type $(1,1)$ uniformly in $\nu$ and $\rho$. Thus
\[
 A_\nu=\big[M_\nu((M(P_\nu G))^2)\big]^{1/2}
 \quad\text{satisfies}\quad
 \|A_\nu\|_{L^{2,\infty}}\lesssim\|M(P_\nu G)\|_2
 \lesssim\|P_\nu G\|_2 .
\]
For $R=R_L$, choose a box $\mathcal B$ as above containing
both $L$ and $y_L-R\supp H_\nu$. Since $|\mathcal B|\lesssim
R^d\rho^{d-1}$ and $|D_{R,W}P_\nu G|\lesssim M(P_\nu G)$,
Cauchy--Schwarz gives
\begin{align*}
 |[(H_\nu)_R*D_{R,W}P_\nu G](y_L)|
 &\lesssim R^{-d/2}\|\psi_\nu\|_2
 \left(\int_{\mathcal B}|M(P_\nu G)|^2\right)^{1/2}\\
 &\lesssim \rho^{(d-1)/2}\|\psi_\nu\|_2\inf_L A_\nu .
\end{align*}
We first sum the absolute values of the samples. Since the cubes
are disjoint and $E=\bigcup_{L\in\cL}L$ has measure at most $V$,
\[
 \sum_L |L|\inf_L A_\nu\le\int_E A_\nu
 \le 2V^{1/2}\|A_\nu\|_{L^{2,\infty}}
 \lesssim V^{1/2}\|P_\nu G\|_2 .
\]
For fixed $\xi\ne0$, the disjoint caps of radius $\rho/3$ about
the $e_\nu$ with $p_\nu(\xi)\ne0$ lie in the strip
$|\theta\cdot\xi|\le(C_3+1)\rho|\xi|$ on $\sd$.
Its measure is $O(\rho)$, so there are $O(\rho^{2-d})$ such caps.
Plancherel gives
\[
 \sum_\nu\rho^{d-1}\|P_\nu G\|_2^2\lesssim\rho\|G\|_2^2 .
\]

Put $X_L=|(H_{R_L}*D_{R_L,W}G)(y_L)|$.
Estimating the discarded part by \eqref{eq:discard} and
Cauchy--Schwarz in $L$, we obtain
\begin{align}
 \sum_L |L|X_L
 &\lesssim V^{1/2}\left(
 \sum_\nu \rho^{(d-1)/2}\|\psi_\nu\|_2\|P_\nu G\|_2
 +B^{-1}\|\psi\|_2\|G\|_2\right)\notag\\
 &\lesssim V^{1/2}\rho^{1/2}\|\psi\|_2\|G\|_2 .
 \label{eq:cap}
\end{align}
The last step follows from Cauchy--Schwarz in $\nu$ and
$\sum_\nu\|\psi_\nu\|_2^2\lesssim\|\psi\|_2^2$.
For $d=1$, \eqref{eq:discard} alone gives \eqref{eq:cap}.

For the fourth moment we use the full kernel $H$.
As at the beginning of the proof, $|D_{R,W}G|\lesssim MG$
gives $X_L\lesssim\|\psi\|_2\inf_L M_2(MG)$. Hence
\[
 \sum_L |L|X_L^4\lesssim\|\psi\|_2^4\int_E M_2(MG)^4
 \lesssim\|\psi\|_2^4\|G\|_4^4 .
\]
By H\"older's inequality and \eqref{eq:cap},
\begin{align*}
 \sum_L |L|X_L^2
 &\le \left(\sum_L |L|X_L\right)^{2/3}
       \left(\sum_L |L|X_L^4\right)^{1/3}\\
 &\lesssim \rho^{1/3}\|\psi\|_2^2
       \|G\|_2^{2/3}\big(V^{1/2}\|G\|_4^2\big)^{2/3}\\
 &\lesssim \rho^{1/3}\|\psi\|_2^2
       \big(\|G\|_2^2+V^{1/2}\|G\|_4^2\big).
\end{align*}
Combining this with \eqref{eq:middle} proves \eqref{eq:sampling},
since $\rho(1+\log(1/\rho))^2+B^{-2}\lesssim\rho^{1/3}$.
\end{proof}

% ----------------------------------------------------------------------
\section{Weak type, the sparse range and sharpness}\label{sec:sharp}
We first deduce the weak bound for any $T$ satisfying \eqref{eq:S}.
A direct estimate
of the sparse form by $\int Mf\,M_a g\,M_a h$ would require control
of the large values of $Mf$ at its weak endpoint. Instead, we choose
the support of $h$ so that every contributing cube meets a point
where the first two maximal functions are small.

\begin{proof}[Proof of \eqref{eq:weak}]
Fix $\alpha>0$ and a bounded measurable set $E\subset\{|T(f,g)|>\alpha\}$
with $m=|E|>0$. Choose $a=\min(2,q)$, so $a'\le2q'$ and
$M_a g\le M_qg$, with $M_\infty g=\|g\|_\infty$. Set
\[
 A=C_d\|f\|_1/m,\qquad D=C_d\|g\|_q/m^{1/q},\qquad
 E'=E\cap\{Mf\le A\}\cap\{M_a g\le D\}.
\]
Since $M_a g\le M_qg$, the weak $(1,1)$ inequality for $M$ gives
$|E'|\ge m/2$ with $C_d$ independent of $q$. Put
$h=\one_{E'}\overline{T(f,g)}/|T(f,g)|$ on $E'$ and zero elsewhere.
If $\nav{h}{a}{Q}>0$, then $Q$ meets $E'$. The averages on $Q$
are thus bounded both by the thresholds on $E'$ and by the respective
maximal functions at any $x\in Q$. In particular,
\[
 \nav{f}{1}{Q}\le\min(Mf(x),A),\quad
 \nav{g}{a}{Q}\le\min(M_ag(x),D),\quad
 \nav{h}{a}{Q}\le M_a h(x).
\]
Integrating on the disjoint major subsets and using \eqref{eq:S} yields
\[
 \alpha m/2\le |\pairing{T(f,g)}h|
 \lesssim_d K_*a'\int_{\rd}\min(Mf,A)\min(M_ag,D)M_ah .
\]
Write $H^*$ for decreasing rearrangement. The weak maximal bounds give
\[
 (Mf)^*(s)\lesssim_d\|f\|_1/s,\quad
 (M_a g)^*(s)\lesssim_d \|g\|_q s^{-1/q},\quad
 (M_a h)^*(s)\lesssim_d \min(1,(m/s)^{1/a}).
\]
By the rearrangement inequality, the preceding integral is bounded
by a dimensional constant times
\begin{align*}
 &\|f\|_1\|g\|_q\left(
 \int_0^m m^{-1-1/q}\dd s+
 m^{1/a}\int_m^\infty s^{-1-1/q-1/a}\dd s\right)\\
 &\hspace{24mm}=\|f\|_1\|g\|_q\,m^{-1/q}
 \left(1+\frac1{1/q+1/a}\right)\le3\|f\|_1\|g\|_q\,m^{-1/q}.
\end{align*}
Since $a'\le2q'$, we get
$\alpha m^{1/r}\lesssim_d K_*q'\|f\|_1\|g\|_q$.
Exhausting the level set and applying Theorem~\ref{thm:sparse} proves
\eqref{eq:weak} for test functions, also with the inputs interchanged.

For $q<\infty$ the estimate extends by density into the complete
quasi-normed space $L^{r,\infty}$. At $q=\infty$ we use the kernel
to justify truncation of $g$, since compactly supported functions need
not approximate $g$ in norm. Fix $f\in L^\infty_c$, $g\in L^\infty$,
and let $g_R=g\one_{B(0,R)}$. For $|x|\le R_0$ and $R'>R>2R_0$ we have,
for $T=\To$ or $T=\Tcut$,
\begin{align}
 |T(f,g_{R'}-g_R)(x)|
 &\lesssim_d\|\Omega\|_\infty\|f\|_1\|g\|_\infty
                  \int_{|z|>R}|z|^{-2d}\dd z\notag\\
 &\lesssim_d\|\Omega\|_\infty\|f\|_1\|g\|_\infty R^{-d}.
 \label{eq:tail}
\end{align}
The limit satisfies \eqref{eq:weak} by Fatou's lemma. Extend in $f$
by density. For fixed finite truncations convergence also follows
locally from the size bound and local $L^1$ convergence of the inputs.
\end{proof}

If both input averages had exponent one, this argument would allow
$q=1$ even with an arbitrary finite exponent on the testing function.
This observation locates the boundary of the sparse range.
\begin{cor}\label{cor:range}
Suppose $1\le r_i<\infty$ and $\sum_i1/r_i>1$. A sparse bound with
exponents $\vr$, uniform over $\|\Omega\|_\infty\le1$ with mean zero,
holds for $\To$ if and only if at most one $r_i$ equals one. The same
range holds for the uniform bound on radial truncations.
\end{cor}

The restriction $\sum_i1/r_i>1$ excludes vacuous estimates.
Indeed $\cA_{\vr}(\vf)\le\eta^{-1}\int\prod_i M_{r_i}f_i$, and for
test functions the integrand is $O(|x|^{-d\sum_i1/r_i})$ at infinity.
Conversely, the successive doubling dilates of a cube containing all
three supports form a sparse family. For nonzero inputs its terms are
positive multiples of $|Q|^{1-\sum_i1/r_i}$.
\begin{proof}[Proof of Corollary~\ref{cor:range}]
Write $r_{(1)}\le r_{(2)}\le r_{(3)}$ for the ordered exponents.
If $r_{(2)}>1$, use Theorem~\ref{thm:sparse} with $p=r_{(2)}$
and increase the averages in the first and third ordered positions.

Suppose there were a $(1,1,s)$ bound for $1\le s<\infty$ with
constant $C_\Omega$. Repeat the preceding level-set argument with
$Mf$ and $Mg$ at heights $C_d\|f\|_1/m$ and $C_d\|g\|_1/m$.
Since $\nav{h}{s}{Q}\le1$,
\[
 \alpha m/2\lesssim_d C_\Omega\|f\|_1\|g\|_1
       \int_0^\infty \min(m^{-1},t^{-1})^2\dd t
 =2C_\Omega\|f\|_1\|g\|_1/m .
\]
This would imply $L^1\times L^1\to L^{1/2,\infty}$, contradicting
\cite[Theorem~1.1 and Sections~3--4]{Honzik}. The counterexamples
there use smooth inputs with separated supports.

For a different ordering, change the base point of the two differences
to the slot with exponent $s$. The resulting transformation $A$ on
$\R^{2d}$ is invertible, with $\|A\|+\|A^{-1}\|\lesssim1$.
The angular part of $K(Aw)$ is bounded, and
\[
 \int_{\sdd}|A\theta|^{-2d}\Omega(A\theta/|A\theta|)\dd\varsigma(\theta)
       =|\det A|^{-1}\int_{\sdd}\Omega\dd\varsigma=0 .
\]
Indeed, integrate $K(Aw)$ over $1<|Aw|<e$, first in polar coordinates
in $w$, then by the change of variables $z=Aw$. 
Moreover, the transformed angular function satisfies
\[
 \left\||A\theta|^{-2d}
 \Omega(\frac{A\theta}{|A\theta|})\right\|_\infty
 \lesssim_d\|\Omega\|_\infty .
\]
Applying the inverse transformation therefore realizes
Honz\'ik's counterexample in any prescribed pair of slots,
up to a dimensional normalization of the kernel.
Since the two inputs have separated supports, the trilinear
integral is absolutely convergent and independent of the
shape of the truncation.
A uniform estimate for truncations would thus imply the
principal-value bound by passage to the limit.
\end{proof}

\subsection{Two lattice tests}
For the sparse constant we can concentrate all three functions,
including the testing function. For a weak norm we need a lower bound
on a set of large measure. The following two variants of the lattice
example of \cite[Section~3]{Honzik} exploit this distinction.

At a dyadic distance $t$ from an output point there are about $t^{2d}$
pairs of input centers. A positive contribution of size $t^{-2d}$ per
pair would give a logarithm on summing over scales. We arrange this
positivity for a single mean-zero kernel by confining all the relevant
directions, for all tests at once, to a set of small surface measure.
\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:sparse}]
Let $e_1$ be the first coordinate vector. Fix $\phi\ge0$ smooth,
supported in the unit ball, with $\int\phi=1$, and write
$\phi_\delta(x)=\delta^{-d}\phi(x/\delta)$. Use three translated
lattices so that every contributing cube has side length bounded
below. For $N=2^k$, $k\ge4$, put
\begin{align*}
 \delta_N&=c_dN^{-4},\qquad
 A_N=[-N,N]^d\cap\Z^d,\qquad Z_i=A_N+(i-1)e_1/3,\\
 f_{i,N}(x)&=\sum_{z\in Z_i}\phi_{\delta_N}(x-z),\qquad 1\le i\le3 .
\end{align*}
The radius is a negative power of $N$ for two reasons. It must be
small enough for the measures of the caps below to be summable, but
its cost in an $L^p$ average must remain bounded when $\log N$ is
comparable to $p'$. The choice $c_dN^{-4}$ meets both requirements.
For small $c_d$ distinct families of supports have distance at least
$1/4$. Let $\mathcal V_N$ be the set of directions of
$(z_3-z_1,z_3-z_2)$ with $z_i\in Z_i$. Each difference takes
$O_d(N^d)$ values and all the vectors have length bounded below.
Thus $\#\mathcal V_N\lesssim_d N^{2d}$, and the directions arising on
the three supports lie in caps of radius $C_d\delta_N$ centered at
$\mathcal V_N$. Denote the union of these caps over all $N$ by $U$.
Then
\[
 \varsigma(U)\lesssim_d\sum_{k\ge4}2^{2dk}\delta_{2^k}^{2d-1}
 =c_d^{2d-1}\sum_{k\ge4}2^{-(6d-4)k}.
\]
Choose $c_d$ so that $\varsigma(U)\le\varsigma(\sdd)/2$ and put
$\Omega=\one_U-\varsigma(U)/\varsigma(\sdd)$. This single function has
mean zero, norm at most one, and value at least $1/2$ in every test.

Fix $z\in A_N$ with $|z|_\infty\le N/4$ and use the third center
$z+2e_1/3$. For each dyadic integer $1\le t\le N/4$, choose both
input lattice indices in $z+([t,2t)^d\cap\Z^d)$. There are $t^{2d}$
pairs, with kernel at least $c_dt^{-2d}$ on the three bumps. Distinct
scales give disjoint pairs. Since every bump has integral one and all
other contributions are nonnegative,
\begin{equation}\label{eq:lattice}
 \pairing{\To(f_{1,N},f_{2,N})}{f_{3,N}}
 \gtrsim_d N^d\sum_{t}t^{2d}t^{-2d}\gtrsim_d N^d\log N .
\end{equation}

We next bound the sparse functional independently of the family.
Every contributing cube $P$ has $\ell(P)\gtrsim_d1$. At most
$C_d\min(\ell(P)^d,N^d)$ bumps of each family meet $P$. For
$1\le b\le2$ disjointness and scaling give
\begin{align*}
 \int_P |f_{i,N}|^b
 &\lesssim_d\min(\ell(P)^d,N^d)\delta_N^{-d(b-1)},\\
 \nav{f_{i,N}}{b}{P}
 &\lesssim_d\delta_N^{-d(1-1/b)}
      \min\{1,(N/\ell(P))^{d/b}\}.
\end{align*}
For cubes of side at most $N$ the major subsets lie in a box of volume
$O_d(N^d)$. For $2^jN<\ell(P)\le2^{j+1}N$ the corresponding volume
is $O_d((2^jN)^d)$. Let $\gamma=\sum_i(1-1/r_i)$. Summing over
these groups, uniformly over sparse families, yields
\begin{align*}
 \cA_{\vr}(\vf_N)
 &\lesssim_d N^d\delta_N^{-d\gamma}
 \left(1+\sum_{j\ge0}2^{-jd(\sum_i1/r_i-1)}\right)
 \lesssim_d N^d\delta_N^{-d\gamma}.
\end{align*}
For all the triples under consideration $\sum_i1/r_i\ge3/2$ and
$\gamma\le3/p'$. To retain the logarithm in \eqref{eq:lattice} while
keeping the concentration factor bounded, take $k=\lceil p'\rceil+4$.
Then
\[
 \delta_N^{-d\gamma}
 \le c_d^{-3d/p'}\,2^{12dk/p'}\lesssim_d1,\qquad \log N\gtrsim p' .
\]
Comparison with \eqref{eq:lattice} finishes the proof.
\end{proof}

For the weak estimate the output point $x$ must range over a box of
volume comparable to $N^d$. We can no longer confine it to a third
lattice. The observation
\[
 \frac{(x-y)-(x-z)}{|(x-y)-(x-z)|}=\frac{z-y}{|z-y|}
\]
provides a direction independent of $x$. It lies on $\sd$, where
small caps have small measure precisely when $d\ge2$.
\begin{proof}[Proof of the lower bound in Corollary~\ref{cor:weak}]
Let $d\ge2$ and keep $A_N,\delta_N,\phi$ from the previous proof, now
with $N=2^k$, $k\ge5$. Put $B_N=A_N+e_1/2$ and
\[
 f_N=\sum_{a\in A_N}\phi_{\delta_N}(\cdot-a),\qquad
 g_N=\sum_{b\in B_N}\phi_{\delta_N}(\cdot-b).
\]
Following \cite[Section~3]{Honzik}, let $U\subset\sd$ be the union,
over all $N$, of caps of radius $C_d\delta_N$ about the directions
of $b-a$. There are $O_d(N^d)$ such differences at each scale, so
\[
 \varsigma(U)\lesssim_d\sum_{k\ge5}2^{kd}\delta_{2^k}^{d-1}
 \lesssim_d c_d^{d-1}\sum_{k\ge5}2^{-(3d-4)k}.
\]
Choose $c_d$ small enough that $\gamma=\varsigma(U)/\varsigma(\sd)\le1/2$.
For $(\theta_1,\theta_2)\in\sdd$ off the null diagonal define
\[
 \Omega(\theta_1,\theta_2)=
 \one_U\left(\frac{\theta_1-\theta_2}{|\theta_1-\theta_2|}\right)-\gamma .
\]
Simultaneous rotation of the two coordinates preserves surface measure.
The indicated direction therefore has uniform distribution on $\sd$,
which gives $\int_{\sdd}\Omega\dd\varsigma=0$. For $y,z$ in the two respective
supports,
\[
 (x-y)-(x-z)=z-y,\qquad
 |(z-y)-(b-a)|\le2\delta_N,\qquad |b-a|\ge1/2.
\]
With $C_d$ sufficiently large the angular factor is at least $1/2$
for every $x$.

For $x\in[-N/4,N/4]^d$ choose the lattice indices of both centers in
$\lfloor x\rfloor+[t,2t)^d$, for dyadic $2\le t\le N/4$, where
the floor is taken coordinatewise. There are $\gtrsim_d t^{2d}$
pairs per scale, each contributing $\gtrsim_d t^{-2d}$. Hence
\[
 \To(f_N,g_N)(x)\gtrsim_d\log N,\qquad
 \|f_N\|_1\lesssim_d N^d,\qquad
 \|g_N\|_q\lesssim_d N^{d/q}\delta_N^{-d/q'}\quad(1<q\le2).
\]
Using $1/r=1+1/q$ gives
\[
 \frac{\|\To(f_N,g_N)\|_{L^{r,\infty}}}{\|f_N\|_1\|g_N\|_q}
 \gtrsim_d\frac{N^{d/r}\log N}{N^{d+d/q}\delta_N^{-d/q'}}
 =(\log N)\delta_N^{d/q'}\gtrsim_d q'
\]
for $k=\lceil q'\rceil+5$. The kernel is independent of $q$.
\end{proof}

% ----------------------------------------------------------------------
\section{Weighted comparison and separate weights}\label{sec:separate}
Throughout this section and the next, we use the
$A_\infty$ characteristic
\[
 [W]_{A_\infty}
 :=\sup_Q \av{W}{Q}
       \exp\big(-\av{\log W}{Q}\big).
\]
The notation $\lesssim_W$ indicates dependence on the
dimension and the corresponding weight characteristic.

The two parts of Theorem~\ref{thm:sawyer} start from the weighted
comparison in Lemma~\ref{lem:CF} below. After testing the sparse bound against a weight, the
averages of $f$ and $g$ that remain are taken on the same cube.
They give the maximal function
\[
 \cM_{1,a}(f,g)(x)=\sup_{Q\ni x}\nav{f}{1}{Q}\nav{g}{a}{Q}
                   \le Mf(x)M_a g(x).
\]
Under {\rm(I)} we can use the product on the right. Under {\rm(II)}
passing to the product would lose the common cube on which the joint
weight condition is imposed.

We use two standard characterizations of $A_\infty=\bigcup_{s>1}A_s$
\cite{GCRF}. If $W\in A_\infty$, then for some $t>1$,
\begin{equation}\label{eq:rh}
 \av{W^t}{Q}^{1/t}\lesssim_W\av{W}{Q}
 \lesssim_W\exp(\av{\log W}{Q}).
\end{equation}
We denote the first property by $W\in\RHS_t$. The second alone
implies $W\in A_\infty$. For $W\in A_s$ and $E\subset Q$,
H\"older's inequality gives
\begin{equation}\label{eq:large}
 W(E)\ge [W]_{A_s}^{-1}(|E|/|Q|)^s W(Q).
\end{equation}
In particular, $W$ is doubling and $W(E_Q)\gtrsim_{W,\eta}W(Q)$
for sparse families.

To divide by a maximal function we use the implication
\begin{equation}\label{eq:inverse}
 W\in A_\infty,\quad B^\epsilon\in A_1,\quad\epsilon>0,\quad
 \gamma\ge0\quad\Longrightarrow\quad WB^{-\gamma}\in A_\infty .
\end{equation}
Indeed, Jensen's inequality and \eqref{eq:rh} give
\[
 \av{WB^{-\gamma}}{Q}
 \le \av{W}{Q}(\einf_Q B)^{-\gamma}
 \lesssim_W [B^\epsilon]_{A_1}^{\gamma/\epsilon}
       \exp(\av{\log(WB^{-\gamma})}{Q}).
\]

We use the same maximal estimate for Lebesgue measure and for
the doubling measure $\mu$ in {\rm(II)}. For either measure $\lambda$, write
\[
 \nav{h}{b}{Q,\lambda}
  =\left(\frac1{\lambda(Q)}\int_Q |h|^b\dd\lambda\right)^{1/b},
 \quad M_{\lambda,b}h(x)=\sup_{Q\ni x}\nav{h}{b}{Q,\lambda},
 \quad M_\lambda=M_{\lambda,1}.
\]
For $0<\alpha<1$,
\begin{equation}\label{eq:power}
 \frac1{\lambda(Q)}\int_Q(M_\lambda h)^\alpha\dd\lambda
 \lesssim_\lambda\frac1{1-\alpha}
       \big(\einf_Q M_\lambda h\big)^\alpha .
\end{equation}
Indeed let $h_1=h\one_{3Q}$. The weak $(1,1)$ bound for $M_\lambda$
and the distribution formula imply, with
$A=\lambda(Q)^{-1}\int_{3Q}|h|\dd\lambda$,
\[
 \frac1{\lambda(Q)}\int_Q(M_\lambda h_1)^\alpha\dd\lambda
 \lesssim_\lambda \int_0^\infty\alpha t^{\alpha-1}
                 \min(1,A/t)\dd t
 =\frac{A^\alpha}{1-\alpha}.
\]
By doubling $A\lesssim_\lambda\einf_Q M_\lambda h$. Any cube meeting
$Q$ and $(3Q)^c$ can be enlarged by a fixed factor to contain $Q$.
Hence $\sup_Q M_\lambda(h-h_1)\lesssim_\lambda\einf_Q M_\lambda h$,
proving \eqref{eq:power}. For Lebesgue measure this gives
$(Mh)^\alpha\in A_1$ whenever $0<Mh<\infty$ almost everywhere.

The comparison below is uniform in both the averaging exponent and
the power of the output. We will need $\delta=1$ for separate weights,
$\delta=r$ to track the dependence on $q$, and $\delta=r/2$ for
joint weights.
\begin{lem}\label{lem:CF}
Suppose $T$ satisfies \eqref{eq:S}. Let $W\in A_\infty$, $1<a\le2$ and $0<\delta\le1$. For either
$B=\cM_{1,a}(f,g)$ or $B=Mf\,M_ag$,
\begin{equation}\label{eq:CF}
 \int_{\rd}|T(f,g)|^\delta W
 \le(C_W K_*a')^\delta\int_{\rd}B^\delta W .
\end{equation}
Here $C_W$ depends on $d$, the sparseness parameter and the
$A_\infty$ characteristic of $W$, uniformly in $a,\delta$.
\end{lem}

\begin{proof}
Assume both inputs are nonzero. We first prove \eqref{eq:CF} for
$\delta=1$. Testing with $W$ requires an exponent for which its
reverse H\"older inequality is valid. We are free to lower $a$ in
\eqref{eq:S} since this only decreases the average of $g$.
With $t>1$ as in \eqref{eq:rh} choose $b=\min(a,t)$, so
$b'\le C_Wa'$. Test at
exponent $b$ with the conjugate phase of $T(f,g)$ times
$\min(W,N)\one_{B(0,N)}$. The $b$-average of this test function
is bounded by $C_W\av{W}{Q}$. Letting $N\to\infty$, we obtain
\begin{align*}
 \int|T(f,g)|W
 &\lesssim_W K_*b'\sup_{\cS}\sum_{Q\in\cS}
     W(Q)\nav{f}{1}{Q}\nav{g}{a}{Q}\\
 &\lesssim_W K_*a'\sup_{\cS}\sum_{Q\in\cS}\int_{E_Q}\cM_{1,a}(f,g)W
 \le C_W K_*a'\int BW .
\end{align*}
We used \eqref{eq:large} in the second line.

For $0<\delta<1$ write
\[
 |T|^\delta W=(|T|B^{\delta-1}W)^\delta
                         (B^\delta W)^{1-\delta}.
\]
This identifies the weight to use in the first part of the proof.
By \eqref{eq:inverse} it suffices to show that
\[
 [B^{1/4}]_{A_1}\lesssim_d1 .
\]
For $B=Mf\,M_a g$, Cauchy--Schwarz and \eqref{eq:power} give
\[
 \av{B^{1/4}}{Q}
 \le \av{(Mf)^{1/2}}{Q}^{1/2}
      \av{(M(|g|^a))^{1/(2a)}}{Q}^{1/2}
 \lesssim_d (\einf_Q B)^{1/4}.
\]
For $\cM_{1,a}$ split the supremum on $Q$ at side length $\ell(Q)$.
The larger cubes can be enlarged to contain $Q$, giving at most
$C_d\einf_Q\cM_{1,a}(f,g)$. The smaller ones give at most
$M(f\one_{3Q})M_a(g\one_{3Q})$. By the local calculation in
\eqref{eq:power},
\begin{align*}
 \av{[M(f\one_{3Q})M_a(g\one_{3Q})]^{1/4}}{Q}
 &\lesssim_d(\nav{f}{1}{3Q}\nav{g}{a}{3Q})^{1/4}\\
 &\le(\einf_Q\cM_{1,a}(f,g))^{1/4}.
\end{align*}

By \eqref{eq:inverse}, $WB^{\delta-1}\in A_\infty$ uniformly.
We may suppose $\int B^\delta W<\infty$. For $0<\delta<1$ the case
already proved gives
\begin{align*}
 \int |T(f,g)|^\delta W
 &\le\left(\int |T(f,g)|B^{\delta-1}W\right)^\delta
       \left(\int B^\delta W\right)^{1-\delta}\\
 &\le(C_W K_*a')^\delta\int B^\delta W .
 \qedhere
\end{align*}
\end{proof}

\subsection{Separating the inputs}
Suppose for the moment that $q<\infty$. To control
$E_t=\{|T(f,g)|>tv\}$ under {\rm(I)}, we want one factor to be
estimated by a strong $L^q(w_2)$ bound for $H=M_a g$. Since
$r+r/q=1$, the factorization
\[
 t^r\mu=(tw_1v/H)^r(H^q w_2)^{r/q}
\]
leaves the integral of $tw_1v/H$ on $E_t$. Thus we need a scalar
Sawyer estimate with $H$ in the measure but absent from the level
set. Dividing both $T$ and $v$ by $H$ achieves exactly this.
We use the maximal inequality and the extrapolation lemma of Li,
Ombrosi and P\'erez \cite[Theorem~1.2 and Lemma~1.9 in the arXiv version]{LOP}.
For $u\in A_1$, $D\in A_\infty$ they give
\begin{align}
 \|Mh/D\|_{L^{1,\infty}(uD)}&\lesssim_{u,D}\|h\|_{L^1(u)},
 \label{eq:scalar}\\
 \|F/D\|_{L^{1,\infty}(uD)}&\lesssim_{u,D}
                         \|G/D\|_{L^{1,\infty}(uD)} .\label{eq:extrap}
\end{align}
In \eqref{eq:extrap} the nonnegative pairs $(F,G)$ must satisfy
$\int FW\le C_W\int GW$ for every $W\in A_\infty$, with controlled
dependence on the weight. One can first use
$\min(F,N)\one_{B(0,N)}$ in this hypothesis and then pass to the
limit. Constants are uniform for bounded weight characteristics.

\begin{proof}[Proof of Theorem~\ref{thm:sawyer} under {\rm(I)}]
We first establish, for $u\in A_1$, $v\in A_\infty$ and $H=M_ag$
with $1<a\le2$ and $g$ nonzero,
\begin{equation}\label{eq:divide}
 \sup_{t>0}t\int_{\{|T(f,g)|>tv\}}\frac{uv}{H}
 \lesssim_{d,u,v} K_*a'\|f\|_{L^1(u)} .
\end{equation}
By \eqref{eq:power}, $H^{1/2}=(M(|g|^a))^{1/(2a)}\in A_1$ uniformly.
Thus $W/H\in A_\infty$ for every $W\in A_\infty$ by \eqref{eq:inverse}.
Applying \eqref{eq:CF} with $\delta=1$ and weight $W/H$ gives
\[
 \int\frac{|T(f,g)|}{K_*a'H}W
 \lesssim_W\int\frac{Mf\,M_ag}{H}W=\int Mf\,W.
\]
Take $D=v/H\in A_\infty$. Applying \eqref{eq:extrap} and
\eqref{eq:scalar} in succession gives
\[
 \left\|\frac{T(f,g)}{K_*a'v}\right\|_{L^{1,\infty}(uv/H)}
 \lesssim_{u,v}\left\|\frac{Mf}{v/H}\right\|_{L^{1,\infty}(uv/H)}
 \lesssim_{u,v}\|f\|_{L^1(u)}.
\]
This proves \eqref{eq:divide} with a constant independent of $a$.

For $1<q<\infty$, choose $t>1$ with $\sigma\in\RHS_t$, using
$\sigma\in A_{q'}$. For $s=1+(q-1)/t<q$,
\[
 [w_2]_{A_s}=\sup_Q\av{w_2}{Q}\av{\sigma^t}{Q}^{(q-1)/t}
 \lesssim [w_2]_{A_q}.
\]
Thus $a=\min(2,q/s)$ gives $1<a<q$ and $w_2\in A_{q/a}$. Hence
\begin{equation}\label{eq:strongH}
 \|H\|_{L^q(w_2)}
 =\|M(|g|^a)\|_{L^{q/a}(w_2)}^{1/a}
 \lesssim_{q,w_2}\|g\|_{L^q(w_2)},\qquad H=M_ag .
\end{equation}
For $E_t=\{|T(f,g)|>tv\}$ the identity $r+r/q=1$ gives
\begin{align}
 t^r\mu(E_t)
 &=\int_{E_t}\left(\frac{tw_1v}{H}\right)^r
                  (H^qw_2)^{r/q}\notag\\
 &\le\left(t\int_{E_t}\frac{w_1v}{H}\right)^r
           \left(\int_{\rd}H^qw_2\right)^{r/q} .\label{eq:splitweights}
\end{align}
Apply \eqref{eq:divide} with $u=w_1$ and then \eqref{eq:strongH}.
Taking $r$-th roots proves \eqref{eq:mixed}. The calculation uses
no local integrability of $\mu$.

For $q=\infty$ take $a=2$, so $H\le\|g\|_\infty$. Replacing $f$ by
$fv$ in \eqref{eq:divide} gives
\[
 t\int_{\{|T(fv,g)|>tv\}}uv
 \le\|g\|_\infty\,t\int_{\{|T(fv,g)|>tv\}}\frac{uv}H
 \lesssim_{u,v}K_*\|f\|_{L^1(uv)}\|g\|_\infty .
 \qedhere
\]
\end{proof}

\subsection{Dependence on the second exponent}
As $q$ decreases to one, every admissible choice $1<a<q$ forces
$q/a$ to approach one as well. A strong bound in \eqref{eq:strongH}
would therefore introduce a second loss in addition to $a'$.
For fixed $A_1$ input weights we can take $a=q$ near one and use a
weak estimate for each maximal factor.
\begin{proof}[Proof of the uniform bound in Theorem~\ref{thm:sawyer}]
Fix $w_1,w_2\in A_1$ and $v\in A_\infty$. Choose $1<q_0\le2$ such
that $v\in\RHS_{q_0}$. For $0<\beta\le q_0$,
\[
 \av{v^\beta}{Q}\le\av{v^{q_0}}{Q}^{\beta/q_0}
 \lesssim_v\av{v}{Q}^\beta\lesssim_v e^{\av{\log v^\beta}{Q}} .
\]
Thus $v^\beta\in A_\infty$ with uniform constants.
For $q\ge q_0$ put $a=(1+q_0)/2$. The $L^{q/a}(w_2)$ norm of
$M$ is bounded uniformly by interpolation between $L^{q_0/a}(w_2)$
and $L^\infty$. Equations \eqref{eq:divide} and \eqref{eq:splitweights}
give a uniform bound in this range.
For $1<q\le q_0$ the scalar extrapolation in \eqref{eq:extrap}
requires weak $L^1$. Raising the desired weak $L^r$ estimate to the
power $r$ produces just that exponent, with denominator $v^r$.
Set $P=Mf\,M_qg$. By \eqref{eq:CF} with $a=q$ and $\delta=r$,
\[
 \int\left(\frac{|T(f,g)|}{K_*q'}\right)^rW
 \le C_W^r\int P^rW,\qquad W\in A_\infty .
\]
The constants are uniform since $1/2<r<1$. Moreover
\[
 \av{\nu}{Q}\le \av{w_1}{Q}^r\av{w_2}{Q}^{r/q}
 \le [w_1]_{A_1}^r[w_2]_{A_1}^{r/q}\einf_Q\nu.
\]
Apply \eqref{eq:extrap} with $u=\nu$, $D=v^r$ to the pair in the
preceding integral inequality. The identity
$\||H|^r\|_{L^{1,\infty}(\mu)}=\|H\|_{L^{r,\infty}(\mu)}^r$ yields
\begin{equation}\label{eq:uniformtransfer}
 \|T(f,g)/v\|_{L^{r,\infty}(\mu)}
 \lesssim K_*q'\|P/v\|_{L^{r,\infty}(\mu)} .
\end{equation}

We have a weak bound for each factor of $P$, whereas the factorization
of the density calls for integrals. To pass between the two, restrict
$P/v$ to a band on which its upper and lower bounds are comparable,
as in \cite[Section~2]{LOPic}. Solving the band inequalities for
$Mf$ and for $M(|g|^q)$ suggests the two denominators below. Set
\[
 E_t=\{tv<P\le2tv\},\qquad
 D_1=\frac{tv}{M_qg},\qquad D_2=\left(\frac{tv}{Mf}\right)^q .
\]
Both $D_i$ belong to $A_\infty$ uniformly in $t,q,f,g$ for nonzero
test functions. Indeed $(M_qg)^{1/2},(Mf)^{1/2}\in A_1$ uniformly,
and \eqref{eq:inverse} applies to $v$ and $v^q$ with powers $1,q$.
On $E_t$ we have
\[
 D_1<Mf\le2D_1,\qquad D_2<M(|g|^q)\le2^qD_2 .
\]
The scalar inequality \eqref{eq:scalar} therefore gives
\begin{align*}
 \int_{E_t}Mf\,w_1
 &\le2\int_{\{Mf>D_1\}}D_1 w_1\lesssim\|f\|_{L^1(w_1)},\\
 \int_{E_t}M(|g|^q)w_2
 &\le2^q\int_{\{M(|g|^q)>D_2\}}D_2 w_2\lesssim\|g\|_{L^q(w_2)}^q.
\end{align*}
Using $tv<P$ on $E_t$ and H\"older's inequality, we obtain
\begin{align*}
 t^r\mu(E_t)
 &\le\int_{E_t}(Mf\,w_1)^r(M(|g|^q)w_2)^{r/q}\\
 &\le\left(\int_{E_t}Mf\,w_1\right)^r
       \left(\int_{E_t}M(|g|^q)w_2\right)^{r/q}
 \lesssim\big(\|f\|_{L^1(w_1)}\|g\|_{L^q(w_2)}\big)^r.
\end{align*}
Finally,
\[
 t^r\mu(\{P>tv\})=\sum_{j\ge0}2^{-jr}(2^jt)^r\mu(E_{2^jt}),
 \qquad \sum_{j\ge0}2^{-jr}\le(1-2^{-1/2})^{-1}.
\]
Taking $r$-th roots and using \eqref{eq:uniformtransfer} proves the
uniform $q'$ estimate.
\end{proof}

% ----------------------------------------------------------------------
\section{The joint weight condition}\label{sec:joint}
Assume $\vw\in A_{(1,q)}$ and $\mu\in A_\infty$. This time
there is no separate $A_q$ hypothesis on $w_2$. Instead of estimating
$M_a g$ in $L^q(w_2)$, we transfer both inputs to the output measure.
To preserve their norms the natural choice is
\[
 F=|f|w_1/\mu,\qquad G=|g|(w_2/\mu)^{1/q}.
\]
Then
\begin{equation}\label{eq:norms}
 \|F\|_{L^1(\mu)}=\|f\|_{L^1(w_1)},\qquad
 \|G\|_{L^q(\mu)}=\|g\|_{L^q(w_2)}.
\end{equation}

Consider first what would happen with two $L^1$ averages. For the
first input we can divide by $m_Q=\einf_Q w_1$. For the second,
H\"older's inequality gives
\[
 \nav{f}{1}{Q}\le\frac{\av{\mu}{Q}}{m_Q}\nav{F}{1}{Q,\mu},
 \qquad
 \nav{g}{1}{Q}\le \av{\mu}{Q}^{1/q}\av{\sigma}{Q}^{1/q'}
                           \nav{G}{q}{Q,\mu}.
\]
The scalar factors combine, by \eqref{eq:joint}, to give at most
$\mathfrak A(\mu(Q)/\nu(Q))^{1/r}$. There are two obstacles to using
this calculation. The sparse hypothesis requires an average of $g$
of order $a>1$, and the maximal theorem for the new input $G$ requires
an average of order $b<q$. Reverse H\"older integrability allows us
to make both changes at once.

\begin{proof}[Proof of Theorem~\ref{thm:sawyer} under {\rm(II)}]
We first show that for some $1<a<b<q$, $a\le2$, we have
\begin{equation}\label{eq:change}
 \nav{f}{1}{Q}\nav{g}{a}{Q}
 \lesssim\mathfrak A
 \left(\frac{\mu(Q)}{\nu(Q)}\right)^{1/r}
 \nav{F}{1}{Q,\mu}\nav{G}{b}{Q,\mu}.
\end{equation}
We need positive moments of $\sigma$ here and of $\nu$ later,
when we test the output. Both follow from \eqref{eq:joint}.
Indeed the identities
\[
 w_1=\nu^{1/r}\sigma^{1/q'},\qquad
 \nu^{-1/(2r-1)}=w_1^{-q'}\sigma,\qquad
 \sigma^{-1/(2q'-1)}=w_1^{-r}\nu
\]
give, since $2r-1=r/q'$ and $2q'-1=q'/r$,
\begin{align*}
 \av{\nu}{Q}\av{\nu^{-1/(2r-1)}}{Q}^{2r-1}
 &\le \av{\nu}{Q}m_Q^{-r}\av{\sigma}{Q}^{r/q'}\le\mathfrak A^r,\\
 \av{\sigma}{Q}\av{\sigma^{-1/(2q'-1)}}{Q}^{2q'-1}
 &\le \av{\sigma}{Q}m_Q^{-q'}\av{\nu}{Q}^{q'/r}\le\mathfrak A^{q'} .
\end{align*}
Thus $[\nu]_{A_{2r}}\le\mathfrak A^r$ and
$[\sigma]_{A_{2q'}}\le\mathfrak A^{q'}$. Fix $t>1$ and $s>1$ such
that $\nu,\sigma\in\RHS_t$ and $\mu\in A_s$.

To lower the exponent on $G$ from $q$ to $b$, write
\[
 |g|=(G\mu^{1/b})\,\sigma^{1/q'}\,\mu^{-\lambda},
 \qquad \lambda=\frac1b-\frac1q>0.
\]
The three factors can be estimated on a cube in $L^b$, $L^{q't}$
and $L^{1/((s-1)\lambda)}$, respectively. The sum of the reciprocal
exponents is
\[
 \frac1b+\frac1{q't}+(s-1)\lambda
 =1-\frac1{q't'}+s\lambda .
\]
We use half the available difference from one to lower $b$ and the
other half to raise $a$. More explicitly, take
\[
 \lambda=\frac1{2s q't'},\qquad
 \frac1b=\frac1q+\lambda,\qquad
 \frac1a=1-\frac1{2q't'}.
\]
Then $1/2<1/a<1$ and $1/a-1/b=1/(q't)+(s-1)\lambda>0$.
Thus $1<a<2$ and $a<b<q$, as required. Applying H\"older on $Q$,
then $\sigma\in\RHS_t$ and $\mu\in A_s$, gives
\begin{align*}
 \nav{g}{a}{Q}
 &\le \av{G^b\mu}{Q}^{1/b}
       \av{\sigma^t}{Q}^{1/(q't)}
       \av{\mu^{-1/(s-1)}}{Q}^{(s-1)\lambda}\\
 &\lesssim \nav{G}{b}{Q,\mu}\av{\mu}{Q}^{1/b}
             \av{\sigma}{Q}^{1/q'}\av{\mu}{Q}^{-\lambda}\\
 &=\nav{G}{b}{Q,\mu}\av{\mu}{Q}^{1/q}\av{\sigma}{Q}^{1/q'} .
\end{align*}
Combining this with the first input estimate above proves
\eqref{eq:change}.

\medskip
\noindent\textit{Choosing the weight for a level set.}
For a set $E$ of finite positive $\mu$-measure we want to estimate
a small moment of $T(f,g)/v$ on $E$. Taking $\delta=r/2$ makes the
change of measure in \eqref{eq:change} a square root. The same square
root occurs on the output side, since
\begin{equation}\label{eq:cancel}
 \mu v^{-\delta}=(\nu\mu)^{1/2},\qquad
 \left(\frac{\mu(Q)}{\nu(Q)}\right)^{\delta/r}
                (\nu(Q)\mu(Q))^{1/2}=\mu(Q).
\end{equation}
This choice is designed to cancel the change-of-measure
factor in \eqref{eq:change} before taking the supremum
over cubes.

We need an $A_\infty$ majorant of $\one_E(\nu\mu)^{1/2}$ whose
mass on $Q$ retains the geometric mean in \eqref{eq:cancel}.
Guided by \eqref{eq:power}, set
\[
 H_E=(M_\mu\one_E)^\theta,\qquad W_E=(\nu\mu)^{1/2}H_E .
\]
The final integral will pair $H_E$ with $|U|^\delta$ for some
$U\in L^{r,\infty}(\mu)$. The rearrangements with respect to $\mu$
satisfy
\[
 (|U|^\delta)^*(u)\le \|U\|_{L^{r,\infty}(\mu)}^\delta u^{-1/2},
 \qquad H_E^*(u)\lesssim\min\{1,(\mu(E)/u)^\theta\}.
\]
To integrate their product at infinity we need $\theta>1/2$.
We claim that such a choice is compatible with
\begin{equation}\label{eq:W}
 W_E\in A_\infty,\qquad
 W_E(Q)\lesssim(\nu(Q)\mu(Q))^{1/2}\einf_Q H_E
\end{equation}
uniformly in $E$.

Indeed, ordinary Cauchy--Schwarz in the identity
$W_E(Q)=\int_Q(\nu/\mu)^{1/2}H_E\dd\mu$ would require
$2\theta<1$ in \eqref{eq:power}. We need a little more than
$L^2(\mu)$ integrability of $(\nu/\mu)^{1/2}$. Since $1/t<1$,
choose $\epsilon>0$ with $(1+\epsilon)/t+(s-1)\epsilon\le1$.
By H\"older with normalized Lebesgue measure on $Q$,
\begin{align*}
 \frac1{\mu(Q)}\int_Q(\nu/\mu)^{1+\epsilon}\dd\mu
 &=\frac{\av{\nu^{1+\epsilon}\mu^{-\epsilon}}{Q}}{\av{\mu}{Q}}\\
 &\le\frac{\av{\nu^t}{Q}^{(1+\epsilon)/t}
        \av{\mu^{-1/(s-1)}}{Q}^{(s-1)\epsilon}}{\av{\mu}{Q}}
 \lesssim\left(\frac{\nu(Q)}{\mu(Q)}\right)^{1+\epsilon}.
\end{align*}
Set $k=2(1+\epsilon)$. Now $k'<2$, so the interval
$1/2<\theta<1/k'$ is nonempty. Fix such a $\theta$.
Equation~\eqref{eq:power} with $\alpha=\theta k'<1$ yields
$\nav{H_E}{k'}{Q,\mu}\lesssim\einf_Q H_E$. Hence
\begin{align*}
 W_E(Q)&\le\mu(Q)\nav{(\nu/\mu)^{1/2}}{k}{Q,\mu}\nav{H_E}{k'}{Q,\mu}\\
       &\lesssim(\nu(Q)\mu(Q))^{1/2}\einf_Q H_E .
\end{align*}
Since $\mu,\nu\in A_\infty$, \eqref{eq:rh} gives
\[
 \av{W_E}{Q}
 \lesssim \av{\nu}{Q}^{1/2}\av{\mu}{Q}^{1/2}\einf_Q H_E
 \lesssim \exp\left(\av{\tfrac12\log\nu+\tfrac12\log\mu+\log H_E}{Q}\right).
\]
This proves the uniform $A_\infty$ assertion.

\medskip
\noindent\textit{Testing and summation.}
Since $H_E=1$ almost everywhere on $E$ with respect to $\mu$,
\eqref{eq:cancel} and \eqref{eq:CF} give
\begin{align}
 \int_E |T(f,g)/v|^\delta\dd\mu
 &\le\int |T(f,g)|^\delta W_E
 \lesssim K_*^\delta\int\cM_{1,a}(f,g)^\delta W_E .\label{eq:test}
\end{align}
Here $a'$ is fixed by the weight data.

To use \eqref{eq:change} before taking the supremum, cover each cube
by a comparable dyadic cube in one of finitely many adjacent grids.
In each grid restrict the side lengths to $[2^{-N},2^N]$. Starting
at the largest scale, stop on maximal subcubes $P$ of $Q$ where
\[
 \nav{f}{1}{P}>4\nav{f}{1}{Q}
 \quad\text{or}\quad \nav{g}{a}{P}>4\nav{g}{a}{Q}.
\]
Their total volume is at most $(4^{-1}+4^{-a})|Q|\le |Q|/2$.
Between stops each average increases by at most a factor of four.
Bounding the supremum by the sum over stopping cubes and letting
$N\to\infty$ by monotone convergence, we obtain
\begin{align*}
 \int\cM_{1,a}(f,g)^\delta W_E
 &\lesssim\sup_{\cS}\sum_{Q\in\cS}
      (\nav{f}{1}{Q}\nav{g}{a}{Q})^\delta W_E(Q)\\
 &\lesssim\sup_{\cS}\sum_{Q\in\cS}
    (\nav{F}{1}{Q,\mu}\nav{G}{b}{Q,\mu})^\delta\mu(Q)\einf_Q H_E\\
 &\lesssim\int (M_\mu F\,M_{\mu,b}G)^\delta H_E\dd\mu .
\end{align*}
The second line follows from \eqref{eq:change}, \eqref{eq:W}
and \eqref{eq:cancel}. For the last line, \eqref{eq:large} gives
$\mu(Q)\lesssim\mu(E_Q)$. On $E_Q$, the two averages are bounded
by $M_\mu F$ and $M_{\mu,b}G$, respectively, and $\einf_Q H_E\le H_E$
almost everywhere. We then sum over the disjoint sets $E_Q$.

Put $U=M_\mu F\,M_{\mu,b}G$ and $m=\mu(E)$. Since $q/b>1$,
the weak $(1,1)$ and strong $(q/b,q/b)$ bounds for $M_\mu$ yield
\[
 U^*(2s)\le (M_\mu F)^*(s)(M_\mu(|G|^b))^*(s)^{1/b}
 \lesssim s^{-1/r}\|F\|_{L^1(\mu)}\|G\|_{L^q(\mu)} .
\]
The rearrangement bounds used to choose $\theta$ now give
\begin{align*}
 \int U^\delta H_E\dd\mu
 &\lesssim\big(\|F\|_{L^1(\mu)}\|G\|_{L^q(\mu)}\big)^\delta
 \left(\int_0^m s^{-1/2}\dd s+
 m^\theta\int_m^\infty s^{-1/2-\theta}\dd s\right)\\
 &=\big(\|F\|_{L^1(\mu)}\|G\|_{L^q(\mu)}\big)^\delta
 \left(2+\frac1{\theta-1/2}\right)m^{1/2}.
\end{align*}
Now take
$E\subset\{|T(f,g)|>tv\}$ with $0<\mu(E)<\infty$. By
\eqref{eq:norms} and \eqref{eq:test},
\[
 t^\delta m\lesssim
 (K_*\|f\|_{L^1(w_1)}\|g\|_{L^q(w_2)})^\delta m^{1/2}.
\]
Dividing by $m^{1/2}$, raising to $1/\delta$ and exhausting the
level set proves \eqref{eq:mixed}.
\end{proof}

For finite $q$, bilinearity and completeness of $L^{r,\infty}(\mu)$
extend \eqref{eq:mixed} by density in both inputs. Even under {\rm(I)},
$\mu$ is $\sigma$-finite, as is seen by restricting to
$B(0,n)\cap\{\mu\le n\}$. For the rough operators, \eqref{eq:tail}
and Fatou's lemma extend \eqref{eq:infty} to $g\in L^\infty$ for
$fv\in L^\infty_c$, and density in $L^1(u)$ then permits $f\in L^1(uv)$.

The proof of {\rm(II)} used the doubling property of $\mu$ both in
the choice of $H_E$ and in the summation over sparse cubes. One might
ask whether the assumption on $v$ in {\rm(I)} would suffice here.
The following example rules this out even for $v\in A_1$.

\begin{exmp}\label{ex:joint}
For every $1<q<\infty$ there are weights $\vw\in A_{(1,q)}$ and
$v\in A_1$ for which \eqref{eq:mixed} fails for the bilinear Riesz
transform $T_0$ with kernel
\[
 K_0(y,z)=\frac{y_1}{(|y|^2+|z|^2)^{(2d+1)/2}} .
\]
\end{exmp}
\begin{proof}
Fix $f=\one_{B(0,1)}$. For large $|x|$ in a cone about $e_1$, the
region $|z-x|<|x|/2$ contributes at least a constant times
$|x|^{-d/2}$ if $g(z)\simeq |x|^{d/2}$ there. This suggests taking
$v$ of order $|x|^{-d/2}$. We choose $w_2$ so that both $|g|^qw_2$
and $\mu$ give comparable mass to each dyadic annulus.

More precisely, let $P(x)=1+|x|$ and set
\[
 w_1=1,\qquad v=P^{-d/2},\qquad w_2=P^{-d(1+q/2)}.
\]
Then
\[
 \nu=P^{-d(q+2)/(2(q+1))},\qquad
 \sigma=P^{d(q+2)/(2(q-1))},\qquad \mu=P^{-d}.
\]
For $\gamma>-d$ we have
$\av{P^\gamma}{Q}\simeq_{d,\gamma}(1+|c_Q|+\ell(Q))^\gamma$.
Indeed, $P$ is comparable to $1+|c_Q|$ on $Q$ if
$|c_Q|\ge2\sqrt d\,\ell(Q)$. Otherwise integrate over
$B(0,C_d\ell(Q))$ for the upper bound and use
$|Q\setminus B(0,c_d\ell(Q))|\ge |Q|/2$ for the lower bound.
Thus $v\in A_1$ and
\[
 \av{\nu}{Q}^{1/r}\av{\sigma}{Q}^{1/q'}
 \simeq (1+|c_Q|+\ell(Q))^{-d(q+2)/(2q)+d(q+2)/(2q)}=1.
\]
The separate hypothesis {\rm(I)} fails. Indeed, $w_2$ is integrable
on $\rd$, so for $Q_R=[-R,R]^d$, $R\ge2$,
\[
 \av{w_2}{Q_R}\av{\sigma}{Q_R}^{q-1}
 \simeq R^{-d}R^{d(q+2)/2}=R^{dq/2}.
\]
The measure $\mu$ also fails to be doubling. For $B_R=B(3Re_1/2,R)$ we have
$\mu(B_R)\simeq1$ and $\mu(2B_R)\ge\mu(B(0,R/2))\simeq\log R$
as $R\to\infty$.

Take $g_R=P^{d/2}\one_{B(0,R)}$ and
$E_R=\{4<|x|<R/2,\ x_1>|x|/2\}$. For $x\in E_R$ and $|y|<1$,
$x_1-y_1\ge |x|/4$, so the kernel is positive for every $z$.
Restricting to $B(x,|x|/2)\subset B(0,R)$ gives
\[
 T_0(f,g_R)(x)\gtrsim |x|^{-2d}
 \int_{B(x,|x|/2)}P(z)^{d/2}\dd z
 \simeq |x|^{-d/2}\simeq v(x).
\]
Since $\mu(E_R)\simeq\log R$ and
$\|g_R\|_{L^q(w_2)}^q=\int_{B(0,R)}P^{-d}\simeq\log R$, we obtain
\[
 \frac{\|T_0(f,g_R)/v\|_{L^{r,\infty}(\mu)}}
      {\|f\|_{L^1(w_1)}\|g_R\|_{L^q(w_2)}}
 \gtrsim (\log R)^{1/r-1/q}=\log R\longrightarrow\infty .
 \qedhere
\]
\end{proof}

\section*{Acknowledgments}

The author is deeply grateful to his advisor, Professor Kangwei Li,
for inspiring this work and for his guidance and constant
encouragement.

\section*{Declaration of AI use}

The author used ChatGPT to assist in developing and checking
mathematical arguments and to improve the exposition.
The author has independently verified all mathematical arguments
and takes full responsibility for the content of the paper.

\bibliographystyle{amsplain}
\bibliography{Rough-Bilinear-Sparse-Sawyer}

\end{document}